\documentclass[11pt,a4paper,twoside]{article}
\usepackage[margin=26mm,top=26mm,bottom=27mm,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,mathtools,amsthm,newtxtext,newtxmath,microtype}
\usepackage{enumitem,fancyhdr,titlesec,booktabs,tabularx,needspace}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage{placeins}
\usepackage[hidelinks,allbordercolors={0 0 0},
 pdftitle={Every NPT State Supported on the Symmetric Subspace Is Distillable},
 pdfauthor={Julius A. Zeiss}]{hyperref}
\usepackage{bookmark}
\titleformat{\section}{\Large\bfseries}{\thesection}{.65em}{}
\titleformat{\subsection}{\large\bfseries}{\thesubsection}{.6em}{}
\titlespacing*{\section}{0pt}{16pt plus 3pt minus 3pt}{7pt}
\titlespacing*{\subsection}{0pt}{10pt plus 2pt minus 2pt}{4pt}
\titleformat{\subsubsection}{\normalsize\bfseries}{\thesubsubsection}{.6em}{}
\titlespacing*{\subsubsection}{0pt}{9pt plus 2pt minus 2pt}{4pt}
\allowdisplaybreaks[2]
\setlist{nosep,leftmargin=1.7em}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}\newcommand{\Tr}{\operatorname{Tr}}\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\ket}[1]{\lvert #1\rangle}\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}\newcommand{\abs}[1]{\left\lvert #1\right\rvert}
\newcommand{\dd}{\,\mathrm d}\newcommand{\Hh}{\mathcal H}
\newcommand{\cl}{\mathcal C}
\newcommand{\eps}{\varepsilon}
\newcommand{\HS}{\mathrm{HS}}

\newcommand{\ED}{E_{\mathrm D}}
\newcommand{\ii}{\mathrm i}
\newcommand{\diag}{\operatorname{diag}}

\newtheoremstyle{mainresult}
  {9pt plus 2pt minus 2pt}{9pt plus 2pt minus 2pt}
  {\itshape\parfillskip=0pt plus .88\linewidth\relpenalty=10000\binoppenalty=10000}{}{\bfseries}{.}{\newline}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ (#3)}}
\theoremstyle{mainresult}
\newtheorem{theorem}{Theorem}
\theoremstyle{plain}
\newtheorem{conjecture}{Conjecture}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\AddToHook{env/proposition/before}{\Needspace{6\baselineskip}}
\newtheorem{corollary}{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\cut}{\mathbin{\vert}}

\begin{document}
\thispagestyle{plain}
\begingroup
\centering
{\fontsize{20}{23}\selectfont Every NPT State Supported on the\\
Symmetric Subspace Is Distillable\par}
\vspace{8pt}
\renewcommand{\thefootnote}{\fnsymbol{footnote}}
{\large Julius A. Zeiss\footnote{\enspace\texttt{jzeiss@physik.rwth-aachen.de}}\par}
\vspace{2pt}
{\small Institute for Quantum Information, RWTH Aachen University, Aachen, Germany\par}
\vspace{3pt}
{\small 20 December 2026\par}
\endgroup
\begin{abstract}
A bipartite state supported on the symmetric subspace is distillable by local operations and two-way classical communication (LOCC) if and only if it has a negative partial transpose (NPT). This holds for every separable local Hilbert space without an energy constraint. If the least eigenvalue of the partial transpose is $-\gamma<0$, identical local filters on at most $\lceil(\ln 2)/(4\gamma)\rceil$ copies extract an entangled qubit pair with positive probability. The order $1/\gamma$ is optimal already for four bosons in two modes. We resolve a conjecture of Song, Chen and Wang by showing that a rank-five two-qutrit state requires at least nine copies and admits extraction from 56. Its one-way yield vanishes in both directions. For all NPT states on symmetric support, a separate protocol guarantees at least $\exp[-T^2/(2\ln2)-O(T)]$ Bell pairs per copy for $T=\ln(1/\gamma)$, uniformly in dimension. Among such states of arbitrary finite dimension, the worst-case distillation rate under completely PPT-preserving operations has order $\gamma^2$ as $\gamma\downarrow0$. The same holds for the infimum of squashed entanglement at gap $\gamma$. Whether two-way LOCC achieves this order remains open. For $N$ bosons in finitely many modes, every state of rank at most $N$ is either a mixture of pure condensates or admits one-copy extraction on every nontrivial particle partition. For several classes of unequal partitions we prove that NPT suffices without a rank assumption.
\end{abstract}

\section{Introduction}\label{sec:intro}

When can two laboratories turn copies of a shared quantum state into Bell pairs? A positive partial transpose (PPT) rules out distillation \cite{HHHbound}. The converse is subtle even for two qutrits. An eigenvector of the partial transpose with negative eigenvalue can have Schmidt rank three. Extracting an entangled qubit pair requires a negative direction of Schmidt rank at most two \cite{HHHqubit,HHHbound}. Taking more copies enlarges the test space but leaves this constraint in place.

We exclude NPT bound entanglement on the symmetric subspace, even in infinite dimension. This settles the example of Song, Chen and Wang \cite[before Example~11, v1]{SCW}. They conjectured that a specific two-qutrit state resists distillation at every block length. Eight copies still fail. A filter on 56 copies succeeds.

\smallskip\noindent\textit{Why symmetry helps.}
T\'oth and G\"uhne \cite{TGPRL,TG} characterized NPT on finite-dimensional symmetric support by a negative correlation of a Hermitian observable with itself. We turn that correlation into a protocol. Exchange symmetry ties a probability to the coherence needed for an entangled output. We amplify the correlation across copies and compress the block to two local levels. Section~\ref{sec:central} gives the copy bound, its optimal order and a stability estimate for imperfect symmetry.

\smallskip\noindent\textit{How much entanglement survives?}
On the qutrit example our 56-copy filter succeeds with mean probability about $3.48\cdot10^{-52}$ per block. Pooling intermediate successes in a second protocol gives more than $2\cdot10^{-16}$ Bell pairs per input. Section~\ref{sec:benchmarks} studies the yield guaranteed by the negative eigenvalue and the effects of register size and feedback.

\smallskip\noindent\textit{How does the particle partition matter?}
Dividing a bosonic system equally gives symmetric support across the laboratories. Section~\ref{sec:unequal} connects zero yield on that cut to a global de Finetti approximation \cite{hexagon}, gives a rank criterion for every cut and identifies unequal cuts on which NPT suffices.

The distillation proof is independent of that approximation and of Faisal's preprint \cite{Faisal} reporting NPT bound entanglement for unrestricted bipartite states. Section~\ref{sec:sketches} sketches the proofs and Section~\ref{sec:discussion} discusses open questions. All proofs are in the appendices.
\clearpage
\section{Main results}\label{sec:results}
\subsection{Distillability on the symmetric subspace}\label{sec:central}

Let $\omega$ be a density operator on $\mathcal K\otimes\mathcal K$ for a separable Hilbert space $\mathcal K$. The swap $F$ sends $\ket{u,v}$ to $\ket{v,u}$. Symmetric support means $F\omega=\omega$, or equivalently $\operatorname{supp}\omega\subseteq\Sym^2(\mathcal K)$. Swap invariance $F\omega F=\omega$ alone allows an antisymmetric component. Write $\Gamma$ for partial transposition on the second system in a fixed orthonormal basis, taken in the Hilbert--Schmidt class. A state is PPT if $\omega^\Gamma\ge0$ and NPT otherwise \cite{Peres}. In the NPT case we call $\gamma=-\lambda_{\min}(\omega^\Gamma)$ the gap.

Each laboratory may act jointly on its share of independent copies. We allow local operations and two-way classical communication (LOCC), with normal operations and finitely many rounds and outcomes at each block length. One-way protocols restrict messages to a single direction.
\begin{itemize}
 \item $r_*(\omega)$ is the least number of copies needed to extract an entangled qubit pair with positive probability. Set $r_*=\infty$ if no such block exists.
 \item $\ED(\omega)$ is the supremum of rates of Bell pairs per original copy achievable with vanishing trace-norm error by trace-preserving LOCC. All failures count towards the input cost.
\end{itemize}
We write $\ln$ for the natural logarithm and give entropies and communication costs in bits.

\begin{theorem}[Symmetric support]\label{thm:equal}
For every $\omega$ with $F\omega=\omega$,
\begin{equation}\label{eq:equal}
 \omega^\Gamma\ngeq0\quad\Longleftrightarrow\quad
 r_*(\omega)<\infty\quad\Longleftrightarrow\quad \ED(\omega)>0 .
\end{equation}
These conditions are also equivalent to the existence of a finite-rank Hermitian $U$ with $\Tr[\omega(U\otimes U)]<0$. If $\lambda_{\min}(\omega^\Gamma)=-\gamma<0$ and $T=\ln(1/\gamma)$, then
\begin{equation}\label{eq:mainbounds}
 r_*(\omega)\le\left\lceil\frac{\ln 2}{4\gamma}\right\rceil,\qquad
 \ED(\omega)\ge\exp\left[-\frac{T^2}{2\ln2}-CT\right]
\end{equation}
for an absolute constant $C$. At the stated copy count identical local filters can attain conditional Bell overlap strictly above $1/2$. Both protocols use a common local subspace of dimension at most $4/\gamma^2$ per copy.
\end{theorem}

The first protocol compresses a block in one step. Appendix~\ref{sec:equal} bounds its mean success probability at the original scaling and its conditional Bell overlap after rescaling. The rate protocol in Appendix~\ref{sec:rate} pools intermediate successes and processes them in pairs.

\subsubsection{A conjectured obstruction in dimension three}\label{sec:examples}

For $0\le x\le1$ let $\omega_x$ be diagonal in the following orthonormal family, with weights given in the left column.
\[
 \begin{array}{cl}
 x & (\ket{00}+\ket{11}-2\ket{22})/\sqrt6,\\[2pt]
 (1-x)/4\ \text{each} &
 (\ket{00}-\ket{11})/\sqrt2,\quad
 (\ket{ij}+\ket{ji})/\sqrt2\quad(0\le i<j\le2).
 \end{array}
\]
At $x=1/7$ Song, Chen and Wang \cite[Example~11 and preceding text, v1]{SCW} excluded one-copy extraction and conjectured failure at every block length. Lei \emph{et al.}~\cite[Propositions~7--8]{LSCL} extended the one-copy exclusion to an interval and ruled out two-copy witnesses in a specified 17-dimensional subspace. Our bounds allow arbitrary local filters.

\begin{proposition}[A rank-five two-qutrit state]\label{prop:qutrit}
At $x=1/7$,
\[
  9\le r_*(\omega_x)\le56,\qquad
  \ED(\omega_x)>2\cdot10^{-16}.
\]
The one-way distillable entanglement in either direction is zero.
\end{proposition}

The exact first successful block size remains unknown.

\subsubsection{Why the copy bound has the optimal order}

The same family shows that the order $1/\gamma$ in Theorem~\ref{thm:equal} is necessary at fixed local dimension. For $0<x<1$ a local change of basis identifies $\omega_x$ with a state of four bosons in two modes, with two particles in each laboratory. In the parametrization below, the weights at excitation counts $0,\ldots,4$ are proportional to $(2,2,6t,2,2)$ and $u$ approaches one at the PPT boundary.

\begin{proposition}[Four particles and two modes]\label{prop:four}
For $0<x<1$ put $t=4x/[3(1-x)]$ and $u=4t+2t^2$. For $0<t<(\sqrt6-2)/2$,
\[
 \frac{2t^2}{1-u}<r_*(\omega_x)
 \le 1+\left\lfloor\frac{\ln2}{-\ln u}\right\rfloor .
\]
As $u\uparrow1$ we have $r_*=\Theta(1/\gamma)$ for $\gamma=-\lambda_{\min}(\omega_x^\Gamma)$. The family is locally unitarily equivalent to four bosons in two modes divided equally.
\end{proposition}

At $x=1/7$ we have $t=2/9$ and $u=80/81$. The filter is guaranteed to work once $u^{-r}=(81/80)^r>2$. Figure~\ref{fig:blocks} shows this crossing and the divergence of both bounds as $u$ approaches one.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize]
\node[anchor=west,font=\small\bfseries] at (-.22,3.8) {(a) Rank-five qutrit pair};
\node[anchor=west,font=\small\bfseries] at (7.5,3.8) {(b) Approach to the PPT boundary};
\begin{scope}[shift={(.45,.32)}]
\fill[black!13] (0,0) rectangle (.736,2.95);
\draw[thin] (0,3)--(0,0)--(5.92,0);
\draw[thin,densely dashed] (0,2.1)--(5.92,2.1);
\foreach \x in {8,16,24,32,40,48,56,64}{
  \draw (.092*\x,0)--+ (0,-.045) node[below]{\x};}
\foreach \y/\value in {0/1,1.05/1.5,2.1/2}{
 \draw (0,\y)--+(-.05,0) node[left] {\value};}
\draw[very thick] plot coordinates {(0.000,0.000000) (0.092,0.026250) (0.184,0.052828) (0.276,0.079738) (0.368,0.106985) (0.460,0.134573) (0.552,0.162505) (0.644,0.190786) (0.736,0.219421) (0.828,0.248414) (0.920,0.277769) (1.012,0.307491) (1.104,0.337584) (1.196,0.368054) (1.288,0.398905) (1.380,0.430141) (1.472,0.461768) (1.564,0.493790) (1.656,0.526213) (1.748,0.559040) (1.840,0.592278) (1.932,0.625932) (2.024,0.660006) (2.116,0.694506) (2.208,0.729437) (2.300,0.764805) (2.392,0.800615) (2.484,0.836873) (2.576,0.873584) (2.668,0.910754) (2.760,0.948388) (2.852,0.986493) (2.944,1.025074) (3.036,1.064137) (3.128,1.103689) (3.220,1.143735) (3.312,1.184282) (3.404,1.225336) (3.496,1.266902) (3.588,1.308989) (3.680,1.351601) (3.772,1.394746) (3.864,1.438430) (3.956,1.482661) (4.048,1.527444) (4.140,1.572787) (4.232,1.618697) (4.324,1.665180) (4.416,1.712245) (4.508,1.759898) (4.600,1.808147) (4.692,1.856999) (4.784,1.906461) (4.876,1.956542) (4.968,2.007249) (5.060,2.058589) (5.152,2.110572) (5.244,2.163204) (5.336,2.216494) (5.428,2.270450) (5.520,2.325081) (5.612,2.380394) (5.704,2.436399) (5.796,2.493104) (5.888,2.550518)};
\draw[thin,dashed] (5.152,0)--(5.152,2.110572);
\fill (5.152,2.110572) circle (2.1pt);
\node[anchor=west] at (.86,2.7) {\((81/80)^r\)};
\draw[thin] (4.72,2.61)--(5.10,2.18);
\node[anchor=east] at (4.83,2.68) {\(r=56\)};
\node at (2.95,-.63) {Block size \(r\)};
\end{scope}
\begin{scope}[shift={(8.30,.32)}]
\foreach \y/\val in {0/0,1/2,2/4,3/6}{
 \draw[black!25,thin] (0,\y)--(6,\y);
 \draw (0,\y)--+(-.05,0) node[left] {\(10^{\val}\)};}
\draw[thin] (0,3.02)--(0,0)--(6,0);
\foreach \i/\x/\lo/\hi in {
   2/0.520/0.500000/0.919425,
   3/1.760/1.002161/1.420367,
   4/3.000/1.502376/1.920429,
   5/4.240/2.002204/2.420414,
   6/5.480/2.502206/2.920413}{
 \draw[line width=1.5pt] (\x,\lo)--(\x,\hi);
 \draw[line width=1.2pt] (\x-.1,\hi)--(\x+.1,\hi);
 \draw[line width=1.2pt] (\x-.1,\lo)--(\x+.1,\lo);
 \node[below] at (\x,-.045) {\(10^{-\i}\)};}
\node[anchor=west] at (.05,2.64) {Bounds on \(r_*\)};
\node at (3,-.67) {Gap parameter \(1-u\)};
\end{scope}
\end{tikzpicture}
\caption{\textbf{Copies required for distillation.} (a) For the state of Proposition~\ref{prop:qutrit}, the ratio $(81/80)^r$ first exceeds 2 at $r=56$. This is a sufficient condition for the proposed filter. The shaded region is excluded for all filters by a separate argument. (b) Each interval runs from the smallest integer allowed by the lower bound in Proposition~\ref{prop:four} to the constructive upper bound. The intervals diverge as the perturbation vanishes even though the number of particles and modes is fixed.}
\label{fig:blocks}
\end{figure}
\FloatBarrier

Watrous \cite{Watrous} proved that arbitrarily many copies can be necessary. His construction has symmetric support in local dimension nine. For related obstructions in local dimension three see Chen and {\DJ}okovi\'c \cite{CD}. Proposition~\ref{prop:four} quantifies the dependence on the gap in a fixed two-qutrit family. Appendix~\ref{app:qutrit} contains the proofs.

\subsubsection{Imperfect symmetry}\label{sec:leak}

For a state $\omega$ on identical local spaces put $\Pi_-=(I-F)/2$, $\omega_-=\Pi_-\omega\Pi_-$ and $\eta=\Tr\omega_-$. How much antisymmetric weight can the distillation test tolerate? An observable gives a test for arbitrary states. The spectral estimate uses swap invariance.

\begin{proposition}\label{prop:robust}
For any state $\omega$, a Hermitian contraction $X$ with
\[
             \Tr[\omega(X\otimes X)]<-2\eta
\]
certifies distillability. The coefficient $2$ in this observable test is optimal. If $F\omega F=\omega$ and $\lambda_{\min}(\omega^\Gamma)=-\gamma<-\eta$, then
\[
 r_*(\omega)\le\left\lceil\frac{\ln2}{4(\gamma-\eta)}\right\rceil .
\]
\end{proposition}

Appendix~\ref{app:leak} gives both estimates and an example attaining the correlation threshold.

\clearpage
\subsection{Quantitative distillation and the limits of LOCC}\label{sec:benchmarks}

How many Bell pairs per input copy does a given gap guarantee? The answer depends on which operations the laboratories may use.

For a class of states $\mathcal S$ and a quantity $E$, write
\[
 f_E(\gamma;\mathcal S)=
 \inf\{E(\rho):\rho\in\mathcal S,\ \lambda_{\min}(\rho^\Gamma)=-\gamma\}.
\]
Unless otherwise indicated, $\mathcal S$ consists of all states on symmetric support in arbitrary finite local dimensions, and we omit it from the notation. A lower bound on $f_E$ applies to every such state. To prove an upper bound it suffices to give one example at each gap. For a rate we always take the distillation limit at fixed state before varying the gap.

With $T=\ln(1/\gamma)$ and binary entropy $h_2$ in bits, Theorem~\ref{thm:equal} and a two-qubit example give
\begin{equation}\label{eq:interval}
 e^{-T^2/(2\ln2)-CT}\le f_{\ED}(\gamma)
 \le 1-h_2(1/2+\gamma)=\frac{2\gamma^2}{\ln2}+O(\gamma^4).
\end{equation}
The interval holds also when infinite-dimensional spaces are included. The upper endpoint is the rate of $\zeta_\gamma=(1/2+\gamma)\Phi^++(1/2-\gamma)\Phi^-$, where $\Phi^\pm$ project onto $(\ket{00}\pm\ket{11})/\sqrt2$. See Appendix~\ref{sec:question}.

The lower bound decreases faster than any power of $\gamma$. We conjecture that a different protocol can reach the order of the upper bound.

\begin{conjecture}[Quadratic two-way yield]\label{conj:quadratic}
There is an absolute constant $c>0$ such that every state $\omega$ supported on $\Sym^2(\mathcal K)$ with $\lambda_{\min}(\omega^\Gamma)=-\gamma<0$ satisfies $\ED(\omega)\ge c\gamma^2$.
\end{conjecture}

\subsubsection{A quadratic benchmark from PPT operations}

To see why quadratic order is a natural target, first allow a larger class of operations. A map is completely PPT-preserving if it is completely positive both before and after conjugation by input and output partial transposes. For $E_{\rm PPT}^{\rm her}$ we allow instruments of such maps summing to a channel. On $n$ inputs fix a maximally entangled target of rank $M_n$ in advance and write $p_n$ for the success probability. The heralded rate is the supremum of $\liminf_n p_n\log_2 M_n/n$ with vanishing conditional trace-norm error on success. A zero success probability contributes zero. Requiring $p_n=1$ gives $E_{\rm PPT}$.

For finite systems, squashed entanglement $E_{\rm sq}$ is half the infimum of the conditional mutual information $I(A;B|E)=S(AE)+S(BE)-S(E)-S(ABE)$ over finite extensions of $AB$, with von Neumann entropies in bits \cite{CW}. We use the extended definitions of \cite{Shirokov} in infinite dimensions, as detailed in Appendix~\ref{sec:ppt-rate}. In finite dimensions,
\begin{equation}\label{eq:chain}
 \ED\le E_{\rm PPT}\le E_{\rm PPT}^{\rm her}\le E_{\rm sq}.
\end{equation}
Wilde's converse \cite[Theorem~5.3]{Wilde} gives the last inequality, even when success becomes rare. Lami \cite[Theorem~2]{Lami} gives the deterministic converse. Lami's binary test gives the lower bound in Proposition~\ref{prop:quadratic}.

\begin{proposition}[Quadratic order]\label{prop:quadratic}
For every finite-dimensional bipartite state with gap $\gamma>0$, with no support assumption,
\begin{equation}\label{eq:lami}
 E_{\rm PPT}(\rho)\ge
 D_{\rm bin}\left(\frac{2(1+\gamma)}3\,\middle\|\,\frac23\right)
 =\frac{\gamma^2}{\ln2}+O(\gamma^3),
\end{equation}
where $D_{\rm bin}$ denotes binary relative entropy in bits. On symmetric support, as $\gamma\downarrow0$,
\[
 f_{E_{\rm PPT}}(\gamma),\quad f_{E_{\rm PPT}^{\rm her}}(\gamma),\quad
 f_{E_{\rm sq}}(\gamma)
 \quad\text{all scale as }\Theta(\gamma^2).
\]
The assertion for squashed entanglement also holds on allowing separable infinite-dimensional local spaces.
\end{proposition}

These are worst-case statements at fixed gap. On an individual state the quantities can differ. For $d=3,4$ let $\sigma_d$ be the uniform mixture of the projectors onto $(\ket{ii}-\ket{jj})/\sqrt2$ over $i<j$. Its LOCC, PPT and heralded PPT rates all equal $\log_2(d/(d-1))$, whereas $E_{\rm sq}(\sigma_d)=1$. Appendix~\ref{sec:heralded} gives this comparison. When the negative eigenvector is spread over many Schmidt coefficients, \eqref{eq:schmidtbound} can strengthen the PPT lower bound.

\clearpage
\subsubsection{Which states suffice for the LOCC conjecture?}\label{sec:locc}

One might expect the coherences between different symmetric basis vectors to matter for a worst-case bound. In fact it suffices to study mixtures of the vectors
\[
  \ket{ii},\qquad \frac{\ket{ij}+\ket{ji}}{\sqrt2}\quad(i<j)
\]
in a common local basis. We call such states \emph{diagonal symmetric}. This reduction preserves the proposed constant even when the initial state acts on an infinite-dimensional space.

A second simplification is available when the negative eigenvector has small Schmidt rank. We call $X$ an eigenmatrix if its vectorization $\ket X=\sum_{ij} X_{ij}\ket{i,j}$ is an eigenvector of $\omega^\Gamma$. The rank of $X$ is the Schmidt rank of $\ket X$.

\begin{proposition}[Reduction and a quadratic case]\label{prop:reduction}
It suffices to prove Conjecture~\ref{conj:quadratic} with the same $c$ for finite-dimensional diagonal symmetric states. If a unit Hilbert--Schmidt Hermitian eigenmatrix $X$ for $-\gamma$ has rank two, then
\[
 \ED(\omega)\ge\gamma^2/(6\ln3).
\]
In particular $f_{\ED}$ restricted to two qubits on symmetric support has order $\Theta(\gamma^2)$.
\end{proposition}

Rank two is special because the protocol can encode the two signs of the observable in a single qubit without keeping a further index. At higher rank the distribution of singular values matters. In particular, let $X$ be a Hermitian eigenmatrix for $-\gamma$ with $\norm X_{\HS}=1$. For fixed $0<\eps<\sqrt{2\ln2}$ the bound in \eqref{eq:spread} gives
\[
  \ln(\norm X_\infty^2/\gamma)\le(\sqrt{2\ln2}-\eps)\sqrt{T}
  \quad\Longrightarrow\quad \ED(\omega)\ge c_\eps\gamma^2 .
\]
Here $\norm X_\infty$ is the largest Schmidt coefficient of $\ket X$. The condition gives a quadratic guarantee when the weight of the eigenvector is sufficiently spread out.

For the four-boson family of Proposition~\ref{prop:four} we have $\ED(\omega_x)=O(\gamma^2)$ as $u\uparrow1$. A matching lower bound remains open.

\subsubsection{Can relative entropy disprove the conjecture?}\label{sec:relentropy}

A common way to bound a distillation rate from above is to compare the input with a state from which no entanglement can be extracted. We allow the comparison state to correlate all $n$ copies and require it to resist extraction only on this one block. We ask whether optimizing over these states could rule out a quadratic yield.

Let $\mathcal U_n$ consist of normalized states on the $n$ input pairs from which no entangled qubit pair can be obtained with positive probability by LOCC on that single block. Neither independence nor symmetry is required. Put
\[
 R_n(\omega)=\inf_{\sigma_n\in\mathcal U_n}D(\omega^{\otimes n}\|\sigma_n).
\]
Then $\ED(\omega)\le\liminf_{n\to\infty}R_n(\omega)/n$.
Here $D$ denotes quantum relative entropy in bits.

\begin{proposition}[Correlated comparison states]\label{prop:comparator}
For every $\omega$ in Theorem~\ref{thm:equal} with gap $\gamma>0$ and every $n\ge1$,
\begin{equation}\label{eq:comparators}
 R_n(\omega)\ge n\big[1-h_2(1/2+\gamma)\big]-1 .
\end{equation}
For $\zeta_\gamma$ the ratio $R_n/n$ converges to $1-h_2(1/2+\gamma)$.
\end{proposition}

Thus the comparison is exact on the two-qubit family attaining the upper endpoint of \eqref{eq:interval}. For any family on symmetric support, the bound via $\liminf_n R_n/n$ alone cannot give $o(\gamma^2)$. See Appendices~\ref{sec:comparators} and~\ref{app:comparison}.

\clearpage
\subsubsection{The cost of keeping a quantum register}\label{sec:family}

Return to the rank-five qutrit state. Each laboratory assigns label zero to the first two levels and label one to the third. The rate protocol begins with two copies. Each party checks whether its own two labels differ, without learning their order. The parties keep the block only when both checks pass. Each laboratory now holds a label qubit and a two-dimensional register recording which of the first two levels occurred.

The odds of different versus equal output labels across the laboratories are $81/80$, the same ratio that governs the filter in Figure~\ref{fig:blocks}(a). The two-copy check succeeds with probability $23/126$. We pool its successes and amplify the odds in successive rounds.

If we discard failures of the randomized 56-copy procedure, even a perfect Bell pair on every success would give fewer than $6.22\cdot10^{-54}$ Bell pairs per original input. The pooling protocol guarantees more than $2\cdot10^{-16}$ in the same units. See Appendices~\ref{app:qutrit-filter} and~\ref{app:qutrit-rate}.

In general let $h\ge1$ be the dimension of each register and let $\beta$ be the probability of different labels minus the probability of equal labels. For $0\le\beta<1$ the odds are $(1+\beta)/(1-\beta)$. The qutrit example has $h=2$ and $\beta=1/161$. After averaging the registers with shared random unitaries controlled by the labels, its conditional state is $T_{2,1/161}$. Varying $h$ at fixed $\beta$ isolates the cost of retaining the index.

Write $F_h$ for the register swap. In the label order $00,01,10,11$, the twirled state for $0\le\beta\le1$ is
\[
 T_{h,\beta}=
 \begin{pmatrix}
 A&0&0&0\\
 0&B&BF_h&0\\
 0&BF_h&B&0\\
 0&0&0&A
 \end{pmatrix},
 \qquad
 A=\frac{(1-\beta)(I+F_h)}{4h(h+1)},\qquad
 B=\frac{(1+\beta)I}{4h^2}.
\]
The state has symmetric support and for $\beta>0$ its gap is $\gamma=\beta/(2h)$. At $\beta=1$ and $h\ge2$ a bit flip on Bob's side gives the swap private bit \cite[Eq.~(48) of the preprint]{HHHO}, also studied in \cite[Example~33]{CF}.

\begin{proposition}[PPT rate of the twirled family]\label{prop:twirled}
For integers $h\ge2$ and $0<\beta\le1/4$,
\begin{equation}\label{eq:twirled}
 E_{\rm PPT}(T_{h,\beta}),\quad E_{\rm PPT}^{\rm her}(T_{h,\beta})
 \quad\text{both scale as }\quad
 \Theta\!\left(\min\left\{\beta^2,\frac{\beta}{h\ln(1/\beta)}\right\}\right).
\end{equation}
The constants are absolute. We take the distillation limit at fixed $h,\beta$.
\end{proposition}

The table compares three choices of $h$ as $\beta\downarrow0$. At $h=1$ the labels alone suffice for a quadratic LOCC yield. At $h=2$, discarding the registers leaves a PPT state for $\beta\le1/3$. Can the laboratories use the information in the registers efficiently enough to recover the quadratic rate?

\begin{center}
\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular*}{.97\linewidth}{@{\extracolsep{\fill}}llll@{}}
\toprule
Auxiliary dimension & Gap $\gamma$ & $E_{\rm PPT}$ & Two-way LOCC\\
\midrule
$1$ & $\beta/2$ & $\Theta(\beta^2)$ & $\Theta(\beta^2)$\\
$2$ & $\beta/4$ & $\Theta(\beta^2)$ & Quadratic lower bound open\\
$\lceil 1/(2\beta)\rceil$ & $\Theta(\beta^2)$ & $\Theta(\beta^2/\ln(1/\beta))$ & $o(\beta^2)$\\
\bottomrule
\end{tabular*}
\end{center}
In the last row $\gamma=\Theta(\beta^2)$, so Conjecture~\ref{conj:quadratic} asks only for a yield of order $\beta^4$. The upper bound $o(\beta^2)$ is consistent with that prediction. At $h=2$ the gap is linear in $\beta$, so an upper bound $o(\beta^2)$ there would disprove the conjecture. See Appendices~\ref{sec:twirled} and~\ref{app:twirled}.

\clearpage
\subsubsection{One-way distillation and the cost of feedback}\label{sec:communication}

At $h=1$ the parties can achieve a quadratic yield, yet for $0<\beta\le1/3$ they cannot distill at any positive rate using messages in only one direction. The obstruction comes from the number of receivers who can share the same state with Alice.

An $(\ell,k)$-extension of $\rho$ is a state on $A_1\cdots A_\ell B_1\cdots B_k$ with marginal $\rho$ on every $A_iB_j$. Ordinary $k$-extendibility on Bob's side means $\ell=1$. The threshold for this family depends only on the total number of sites, even for many copies.

\begin{proposition}[Exact extension threshold]\label{prop:extensions}
Let $h,n,\ell,k\ge1$ be integers, $m=\ell+k$ and $0\le\beta\le1$. Then $T_{h,\beta}^{\otimes n}$ has an $(\ell,k)$-extension if and only if
\[
 \beta\le b_m:=\frac{4\lfloor m^2/4\rfloor}{m(m-1)}-1
 =\begin{cases}
  1/(m-1),&m\text{ even},\\
  1/m,&m\text{ odd}.
 \end{cases}
\]
In particular, for $0<\beta\le1/3$ the one-way distillable entanglement vanishes in both directions, while $\ED(T_{h,\beta})>0$.
\end{proposition}

For example, the threshold for one sender and two receivers is $1/3$. Above this value the extension argument leaves the one-way rate undecided. Below it, one might still hope to distill at positive rate with a vanishing amount of feedback per input.

\smallskip\noindent\textit{How much communication is necessary?}
At each fixed $0<\beta\le1/3$, positive yield requires a positive expected bit rate in \emph{each} direction. For a quadratic rate in the bias, the lower bound on the expected cost per Bell pair approaches half a bit in each direction. The finite-block estimate below quantifies this statement.

Count communication in a public binary tree, including information conveyed by timing or stopping. Public history determines the next speaker. We allow shared randomness and arbitrary local quantum memory. A sequence with target ranks $M_n$ has reliable rate $R=\liminf_n(\log_2 M_n)/n$ if the unconditional expectation of the target projector tends to one.

\begin{proposition}[Communication in each direction]\label{prop:feedback}
Let $0<\beta\le1/3$, let $k$ be the largest odd integer at most $1/\beta$ and put $a=1/(k-1)$. For $c\in\mathbb N_0$ and an LOCC protocol on $n$ copies of $T_{h,\beta}$ with maximally entangled target of rank $M$, let $F_{\le c}$ be the contribution to the overlap from transcripts using at most $c$ bits from Bob to Alice, without renormalization. For $0<r<a$,
\begin{equation}\label{eq:feedback}
 F_{\le c}\le 2^c\left(\frac{(1+3r)^n}{M}\right)^{\ln(k-1)/\ln(1/r)} .
\end{equation}
The same holds in the reverse direction. At fixed $\beta$, a positive reliable rate requires a positive expected bit rate in each direction. For a family of reliable rates $R(\beta)=\Theta(\beta^2)$, each direction requires at least $1/2-o(1)$ bits per Bell pair in expectation as $\beta\downarrow0$, after the distillation limit.
\end{proposition}

At $h=1$ a quadratic yield is attainable. At $h=2$ it specifies a necessary cost for a hypothetical quadratic-rate protocol. The extension threshold is the same in both cases. It cannot tell us whether the extra register prevents a quadratic yield. Appendix~\ref{app:communication} proves both communication results.
\clearpage
\subsection{Bosonic particle partitions}\label{sec:unequal}

The four-boson example belongs to a much larger class of systems. When two laboratories hold equal numbers of bosons, the state has symmetric support across the laboratories. With unequal numbers, the particles still have full exchange symmetry. How much does that symmetry tell us about distillation across the given partition?

Let $\Hh_j=\Sym^j\C^d$, $d\ge2$, and let $\rho$ be supported on $\Hh_N$.
For $p+q=N$ the inclusion $\Hh_N\subset\Hh_p\otimes\Hh_q$ defines
the particle partition $p\cut q$. We assume full local control of the
two registers. Write $\ED(\rho;q)$ for the two-way yield
when the second laboratory holds $q$ particles. The proofs are in
Appendix~\ref{app:exact}.

\subsubsection{Equal partitions and a common condensate approximation}

Theorem~\ref{thm:equal} applies to equal partitions, also for separable
infinite-dimensional one-particle spaces and for several separately
symmetric species if each is divided equally. For the following results take
$d<\infty$. Write $\rho_k$ for the normalized $k$-particle marginal,
$P_k(u)=\ket{u^{\otimes k}}\bra{u^{\otimes k}}$ for a unit orbital $u$
and $\cl_N=\operatorname{conv}\{P_N(u):\norm u=1\}$.

\begin{corollary}\label{cor:global}
If $\ED(\rho;m)=0$ on the equal cut of $N=2m$ particles, then a single finitely supported probability measure $\mu$ on unit orbitals satisfies
\[
 \left\|\rho_k-\int P_k(u)\dd\mu(u)\right\|_1
 \le C_d\frac{k(k-1)}{N^4},\qquad 1\le k\le N .
\]
\end{corollary}

The same measure must work for all $k$, including the full $N$-particle state. For fixed $d$ the error at $k=N$ is $O_d(N^{-2})$ in trace norm. The hypothesis requires \emph{exactly} zero yield at the stated particle number. This application uses the global de Finetti estimate of \cite[Theorem~3]{hexagon}.

\subsubsection{One-copy extraction on every partition}\label{sec:bosoncriteria}

We now allow the two laboratories to hold different numbers of particles. Recall that $\cl_N$ consists of mixtures of pure condensates, in each of which all $N$ particles occupy the same orbital. At sufficiently low rank, failure of one-copy extraction on just one cut forces the entire state to be such a mixture.

\begin{theorem}[One copy on every cut]\label{thm:rank}
Let \(\rho\) have support in \(\Hh_N\). If \(\operatorname{rank}\rho\le N\), then either \(\rho\in\cl_N\) or one copy yields an entangled qubit pair with positive probability on every nontrivial particle split. The same alternative holds if every compression to \(\Sym^N W\), \(\dim W=2\), has rank at most \(N\).
\end{theorem}

The second hypothesis asks only that every two-mode compression have a nontrivial kernel. Appendix~\ref{app:rank} explains how to recover a single mixture from these two-mode data.

\subsubsection{An auxiliary test for unequal partitions}

Without a rank bound we concentrate on a specified cut. Write $N=2m+s$ with $m,s\ge1$. Alice can split her $m+s$ particles locally into $m$ particles in $A$ and $s$ surplus particles in $C$. Bob holds $m$ particles in $B$. The physical partition is $AC\cut B$.

In normalized occupation bases, extend $Q=\rho^{\Gamma_B}$ by zero from the physical space $\Hh_{m+s}\otimes\Hh_m$ to $\Hh_m\otimes\Hh_s\otimes\Hh_m$. We keep the partial transpose on $B$ throughout. Only the partition used to measure the Schmidt rank of a test vector changes.

\smallskip\noindent\textbf{Auxiliary criterion (Lemma~\ref{lem:aux}).}
If for some $r\ge1$ a vector $v$ of Schmidt rank at most two across $C^r\cut A^rB^r$ satisfies $\langle v|Q^{\otimes r}|v\rangle<0$, then $\ED(\rho;m)>0$ on $AC\cut B$.

\smallskip
This criterion lets us test vectors of high Schmidt rank on the physical partition. It does not bound the number of copies needed for the physical filter. We use it to settle three classes of unequal partitions.

\clearpage
\begin{theorem}[NPT on unequal cuts]\label{thm:classes}
For \(m,s\ge1\), NPT on \((m+s)\cut m\) is equivalent to distillability
on that cut in each of the following cases.
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item The state is diagonal in an occupation basis.
\item There are two modes and \((m-1)s\le m(m+2)-1\).
\item We have $s=1$ and $\rho$ commutes with $\sum_{i=1}^N h_i$,
where $h_i$ acts on particle $i$ by the same nonscalar Hermitian
operator $h$. There are three modes, or four modes with two
eigenspaces of $h$ of dimension two each.
\end{enumerate}
\end{theorem}

Case (i) allows any number of modes and any unequal partition. Case (ii) permits arbitrary coherences in two modes but restricts the cut. For instance, for a two-particle laboratory facing a larger one, it covers up to seven surplus particles. Case (iii) replaces diagonality by a conservation law for a single-particle observable. The three arguments are in Appendix~\ref{app:classes}.

\subsubsection{Which occupation coherences can be allowed?}

Theorem~\ref{thm:classes}(i) concerns mixtures of occupation states. The next criterion also allows coherences. Its purpose is to identify blocks of the partial transpose in which two possible occupations of the surplus register suffice for the auxiliary test.

Index the physical rows of $Q$ by the occupations $\lambda,\kappa$ of
$AC,B$. Put $w=\lambda-\kappa$ and $(w_+)_i=\max(w_i,0)$. Join two
rows when the corresponding matrix entry is nonzero.

\begin{proposition}\label{prop:cover}
Suppose that for each component one can choose at most two occupations
$\nu$ of $s$ particles so that every row in the component satisfies
$w_+\ge\nu$ entrywise for at least one choice. Then NPT implies
distillability on the physical cut. In particular this holds for $s=1$
in any number of modes if the real span of all differences of occupations
coupled by nonzero entries of $\rho$ has dimension at most one.
\end{proposition}

For $s=1$ this includes an arbitrary occupation diagonal with one
conjugate pair of off-diagonal entries.
In two modes the criterion also applies for any $s$ if all occupation
changes in the first mode are multiples of an integer $L$ with $2L>N$.

\subsubsection{One auxiliary test can require many physical copies}

A single copy can admit a negative auxiliary test of Schmidt rank one even when the first successful physical filter requires arbitrarily many copies. This distinction already occurs for five particles in two modes. A weight-$k$ Dicke vector is the normalized symmetric vector with $k$ particles in the second mode.

\begin{proposition}\label{prop:separation}
Consider five bosons in two modes on a $3\cut2$ partition. Take the
mixture of normalized Dicke vectors with weight-$k$ probability
proportional to
\[
 \binom5k\big(1+2^k-\eps\mathbf1_{\{k=0\}}\big),
 \qquad 0<\eps<1 .
\]
On one copy there is a negative test of Schmidt rank one across
$C\cut AB$. On the physical cut $AC\cut B$,
$r_*=\Theta(1/\eps)=\Theta(1/\gamma)$ as $\eps\downarrow0$,
where $-\gamma$ is the least eigenvalue after partial transpose on
the two-particle bank.
\end{proposition}

Here Theorem~\ref{thm:classes} decides distillability for every $\eps$ in the stated range. The divergence of $r_*$ concerns the resources needed to realize that conclusion. Appendices~\ref{app:cover} and~\ref{app:separation} give the proofs of Propositions~\ref{prop:cover} and~\ref{prop:separation}.
\FloatBarrier
\clearpage
\section{Proof sketches}\label{sec:sketches}

\subsection{How symmetry makes a negative eigenvalue usable}

A negative eigenvector can involve arbitrarily many local directions. Each laboratory must nevertheless compress its share of a block of copies to a single qubit. Symmetry supplies both a choice of observable and a coherence that survives the compression.

\smallskip\noindent\textit{Finding a finite observable.}
View the negative eigenvector as the matrix of an operator in one laboratory. Symmetry lets us choose this operator Hermitian. Its correlation with itself in the original state is negative. In infinite dimension the choice of a finite subspace matters. An arbitrary sequence of approximations can approach the gap from below, costing an extra copy at a rounding boundary. We keep the eigenspaces of the observable with sufficiently large absolute eigenvalues. The loss of negative correlation is controlled by the probability of discarding the other eigenspaces. What matters for the ceiling is the gap \emph{after} normalization on success.

\smallskip\noindent\textit{Designing two rows of a filter.}
Suppose both parties use rows proportional to $\bra x$ and $\bra y$. The important identity on symmetric support is
\[
 \bra{x,y}\omega\ket{y,x}=\bra{x,y}\omega\ket{x,y}.
\]
It turns the population of $01$ into a coherence between $01$ and $10$. The target is to make this population larger than the geometric mean of the $00$ and $11$ populations. Writing the observable as $P-R$ with positive and negative parts $P,R$, the quantity $\Tr[\omega(P\otimes R)]$ plays the role of the $01$ population before compression. Negative correlation gives this term an advantage over the geometric mean.

Tensor powers amplify the advantage. The danger is that compressing each copy separately could consume it. We choose one independent random phase per basis string of the entire block. Averaging the unnormalized outputs preserves the cross term and increases the geometric mean by at most a factor of two. The ratio of the geometric mean to the cross term before compression is strictly below $e^{-4\gamma r}$ by \eqref{eq:finite-ratio}. This strict inequality explains why the ceiling in \eqref{eq:mainbounds} works even when $(\ln2)/(4\gamma)$ is an integer. Appendix~\ref{sec:equal} handles the normalization and the Bell overlap. Appendix~\ref{app:leak} estimates how much coherence survives imperfect symmetry.

\smallskip\noindent\textit{The two-qutrit example.}
At $x=1/7$ one row selects a single string. Only the other diagonal estimate costs a factor of two, so the sufficient comparison becomes $(81/80)^r>2$. To exclude small blocks we use the four-boson description to compare two separable positive operators. Separability lets us test one copy at a time inside a joint filter without increasing the Schmidt rank of the remaining test. The same comparison works up to the PPT boundary in Proposition~\ref{prop:four}.

\subsection{From one success to a rate}

Each party records the sign of the observable in a qubit and keeps the eigenvector index in a quantum register. A check of the relative parity of two qubits amplifies the preference for different labels across laboratories. Measuring the labels themselves would destroy the coherence. The parties compare parities, pool successes and repeat.

Large registers make later comparisons expensive. Compressing them too early can erase the bias. Appendix~\ref{sec:rate} distributes a fixed loss in the initial log odds across the rounds. As the bias grows, smaller registers suffice. Summing their logarithmic costs gives the term $T^2/(2\ln2)$ in Theorem~\ref{thm:equal}. For the qutrit example, ten rounds of parity checks and register reductions prepare the pairs used for hashing.

\smallskip\noindent\textit{Reducing the quadratic conjecture.}
In finite dimensions we diagonalize the full Hermitian eigenmatrix $X$ for $-\gamma$. Averaging over common random diagonal unitaries in this basis preserves the gap and gives a diagonal symmetric state. For the infinite-dimensional reduction, the gain in the conditional gap on passing to a finite subspace compensates for failures of the projection. Appendix~\ref{sec:question} accounts for both effects.

\clearpage
\noindent\textit{Comparing operations.}
We use a negative eigenvector in Lami's binary test to distinguish the input from PPT states. Wilde's converse limits the expected yield even when a PPT instrument can report failure. The upper examples in Proposition~\ref{prop:quadratic} use two qubits from a larger Dicke state. Different numbers of the other qubits provide extensions for estimating squashed entanglement. Appendix~\ref{app:comparison} uses correlations of two local signs to control relative entropy even when the comparison state correlates all the copies.

\smallskip\noindent\textit{Varying the auxiliary dimension.}
Starting from $T_{h,\beta}$ we move weight between the symmetric and antisymmetric register subspaces in the equal-label sector. The acceptance probability of a distillation test becomes a polynomial in that weight. Bounds on a real interval and on a complex disk together give the logarithmic loss in Proposition~\ref{prop:twirled}. The matching construction combines tests at several frequency scales. Cancellation controls their partial transposes.

\smallskip\noindent\textit{The direction of communication.}
If Alice could broadcast her messages to two receivers with identical marginals, both could run the same decoder. A nearly perfect Bell pair cannot be shared this way. For the qutrit example a six-particle extension provides the second receiver. For $T_{h,\beta}$, counting disagreeing bits gives the extension threshold. To bound the feedback cost, we study a one-way simulation that guesses the return messages and average over choices of receivers.

\subsection{Distillation across particle partitions}

\textit{One mixture from many planes.}
For Theorem~\ref{thm:rank}, failure on one cut lets us choose a binary kernel polynomial with simple roots. These roots identify candidate condensates. Varying a plane of maximal compressed rank produces orthogonal vectors depending holomorphically on the plane parameters. The constant sum of their squared norms forces each vector to be constant. This gives a single mixture in the full one-particle space.

\smallskip\noindent\textit{The surplus particles.}
Alice projects the surplus register, leaving equal numbers on both sides. Under zero yield, Theorem~\ref{thm:equal} constrains every such projection across any number of copies. A result on positive maps with qubit input \cite{MHRW} extends the constraint from product tests to auxiliary Schmidt rank two. Occupation and charge differences let us construct such tests block by block. In two modes we use a density argument for tuples of binary forms.

\subsection{Guide to the proofs}

\newcommand{\proofpages}[2]{\pageref{#1}%
  \ifnum\getpagerefnumber{#1}=\getpagerefnumber{#2}\relax
  \else--\pageref{#2}\fi}

\begingroup
\small
\renewcommand{\arraystretch}{1.2}
\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lllr@{}}
\toprule
Result & Argument & Appendix & Pages\\
\midrule
Theorem~\ref{thm:equal} & Projection, filters and copy bound & \ref{sec:equal} & \proofpages{sec:equal}{end:filter}\\
Theorem~\ref{thm:equal} & Yield per original input & \ref{sec:rate} & \proofpages{sec:rate}{end:yield}\\
Propositions~\ref{prop:qutrit}--\ref{prop:four} & Qutrit family, one-way obstruction and rate & \ref{app:qutrit} & \proofpages{app:qutrit}{end:qutrit}\\
Proposition~\ref{prop:robust} & Antisymmetric weight & \ref{app:leak} & \proofpages{app:leak}{end:leak}\\
Proposition~\ref{prop:quadratic} & Quadratic PPT rates and strict comparison & \ref{sec:ppt-rate}--\ref{sec:heralded} & \proofpages{sec:ppt-rate}{end:quadratic}\\
Proposition~\ref{prop:reduction} & Diagonal symmetric states and rank two & \ref{sec:question} & \proofpages{sec:question}{end:reduction}\\
Proposition~\ref{prop:comparator} & Correlated comparison states & \ref{sec:comparators}, \ref{app:comparison} & \pageref{sec:comparators}, \proofpages{app:comparison}{end:comparison}\\
Proposition~\ref{prop:twirled} & Twirled states and matching PPT bounds & \ref{sec:twirled}, \ref{app:twirled} & \pageref{sec:twirled}, \proofpages{app:twirled}{end:twirled}\\
Propositions~\ref{prop:extensions}--\ref{prop:feedback} & Extensions and communication & \ref{sec:extensions}--\ref{sec:feedback} & \proofpages{sec:extensions}{end:feedback}\\
Corollary~\ref{cor:global} & Equal partitions and global approximation & \ref{app:global} & \pageref{app:global}\\
Theorem~\ref{thm:rank} & Rank bound on all partitions & \ref{app:rank} & \proofpages{app:rank}{end:rank}\\
Theorem~\ref{thm:classes} & Auxiliary rank and unequal partitions & \ref{app:aux}--\ref{app:classes} & \proofpages{app:aux}{end:classes}\\
Propositions~\ref{prop:cover}--\ref{prop:separation} & Occupation differences and physical copies & \ref{app:cover}--\ref{app:separation} & \proofpages{app:cover}{end:copies}\\
\bottomrule
\end{tabular*}\par
\endgroup
\clearpage
\section{Discussion and open problems}\label{sec:discussion}

Theorem~\ref{thm:equal} excludes NPT bound entanglement on symmetric support. The rank-five example separates positive two-way yield from one-way distillability and shows how difficult it can be to detect distillability at finite block length.

\subsection{How many copies are necessary?}

Which block size first allows a successful filter on $\omega_{1/7}$? The lower bound $r_*\ge9$ covers every physical filter, whereas $r_*\le56$ comes from one construction. Appendix~\ref{app:qutrit} explains why our one-copy comparison cannot improve the exclusion. Even an exact threshold would leave the yield undetermined. For the four-boson family we know the optimal order of the copy count, while the order of the two-way yield remains open.

\subsection{Is the quadratic rate attainable by LOCC?}

Conjecture~\ref{conj:quadratic} asks for a dimension-independent lower bound $\ED(\omega)\ge c\gamma^2$. A positive answer would determine the worst-case order in \eqref{eq:interval}. Proposition~\ref{prop:reduction} reduces the conjecture to finite-dimensional diagonal symmetric states without a loss in the constant. A negative answer would require a converse sensitive to the restrictions on LOCC. Neither the PPT rate nor the correlated relative entropy comparison can establish such a counterexample.

\smallskip\noindent\textit{A test case with local dimension four.}
Can two-way LOCC achieve order $\beta^2$ on $T_{2,\beta}$ as $\beta\downarrow0$? Here $\gamma=\beta/4$. The PPT rate has exactly this order, yet for $\beta\le1/3$ discarding the registers leaves a PPT state and the one-way yield vanishes in both directions. An upper bound $o(\beta^2)$ here would refute Conjecture~\ref{conj:quadratic}. A quadratic lower bound would settle this test case and leave the general conjecture open.

\subsection{How much feedback is enough?}

At a fixed bias the admissible extension sizes in Proposition~\ref{prop:extensions} are independent of $h$. Can a protocol that achieves a positive rate use close to the minimum amount of communication? How does that cost depend on the dimension of the register?

If two-way LOCC attains quadratic order at $h=2$, Proposition~\ref{prop:feedback} requires at least $1/2-o(1)$ classical bits per Bell pair in \emph{each} direction on average. Whether a protocol can approach this communication cost while attaining that rate remains open.

\subsection{Does NPT suffice on every unequal particle partition?}

For an equal partition, exact zero yield gives the global approximation of Corollary~\ref{cor:global}. A sequence of positive yields tending to zero does not meet that hypothesis. For an unequal partition, even the implication from zero yield to PPT is open beyond the classes treated here.

The dimension count at the end of Appendix~\ref{app:exact} shows why a one-copy density argument cannot settle all two-mode cases. A counterexample would require a single fixed NPT state with no successful protocol at \emph{any} block length. The diverging copy counts in Proposition~\ref{prop:four} illustrate why excluding longer and longer blocks for different states would leave this question unresolved.

\medskip
\noindent\textbf{Acknowledgements.}
The author acknowledges support from the European Research Council (ERC) under Grant Agreement No.~948139 and from the Deutsche Forschungsgemeinschaft (DFG, German Research Foundation) under Germany's Excellence Strategy -- EXC~2004/2 -- 390534769 (ML4Q-2).

\smallskip\noindent\textbf{Use of AI.}
The author conceived this project after establishing a quantum de Finetti theorem without a partial trace~\cite{hexagon}. The author directed the research and contributed initial proof ideas for several of the results. ChatGPT Astra 6.3 assisted throughout all stages of the research and the preparation of the manuscript. The author has reviewed all proofs and understands their main arguments at a conceptual level. A more detailed examination of the proofs and formal verification in Lean are currently underway.\par
\clearpage
\appendix
\section{Distillation by identical local filters}\label{sec:equal}

We prove the equivalences and the copy bound in Theorem~\ref{thm:equal}. From an eigenvector of the partial transpose with negative eigenvalue we construct a finite-rank observable. Its positive and negative parts determine how to choose the two rows of a local filter. Appendix~\ref{sec:rate} gives a separate protocol for the rate bound.

The converse arguments also apply to pointwise trace-norm limits of finite-round protocols with normal local operations and finitely many outcomes at each fixed block length. For the infinite-dimensional LOCC conventions see \cite[Sec.~II.C of the preprint]{YKHL}. Another class for which NPT suffices in infinite dimension consists of bipartite Gaussian states \cite{GDCZ}. Here the constraint is on the support of the density operator and no Gaussian hypothesis is needed.

\subsection{Partial transpose and the PPT obstruction}\label{sec:ppt}

Partial transposition permutes matrix entries in the fixed product basis and hence preserves the Hilbert--Schmidt norm. Since $\norm{\omega}_{\HS}\le\norm{\omega}_1=1$, the operator $\omega^\Gamma$ is Hilbert--Schmidt, compact and self-adjoint. A negative spectral infimum is therefore an eigenvalue. The partial transpose need not be trace class. If it is positive, its unchanged diagonal sums to one, so it is trace class of trace one.

Let $f$ be the overlap of the output of a trace-preserving LOCC protocol on $r$ copies with a maximally entangled target of Schmidt rank $M$. For every input state we have $Mf\le\norm{\omega^\Gamma}_1^r$, allowing $+\infty$ on the right.

We can take finite outputs by projecting locally onto the target spaces and recording failure in orthogonal flags. First restrict the input to finite local subspaces as well. Each branch then admits a finite family of product Kraus operators. Indeed, let each laboratory prepare a local maximally entangled pair and run the protocol on one half of each pair. The output of the branch together with the untouched halves gives its Choi operator up to normalization. It is separable across the laboratories, also for limits of protocols by closedness in finite dimension. A finite decomposition into pure products gives the required Kraus operators.

Composing the channel with partial transposition at both input and output replaces each Kraus operator $A\otimes B$ by $A\otimes\overline B$. The resulting map is again a channel and contracts the trace norm on Hermitian inputs. Since the partially transposed target projector has operator norm $1/M$, trace duality gives the claimed inequality, also for unnormalized inputs.

\Needspace{7\baselineskip}
Now let $E_m$ project onto the first $m$ basis vectors, or all of them if fewer, and put $Q_m=E_m\otimes E_m$ and $\omega_m=Q_m\omega Q_m$. Then $\omega_m^\Gamma=Q_m\omega^\Gamma Q_m$ and $\omega_m\to\omega$ in trace norm by finite-rank approximation. At fixed $r$, apply the finite bound to $\omega_m^{\otimes r}$ and pass to the limit on the output. On the input side it suffices to use $\norm{Q_m\omega^\Gamma Q_m}_1\le\norm{\omega^\Gamma}_1$ when the latter is finite. Taking logarithms, dividing by $r$ and letting $r\to\infty$ with $f\to1$ gives
\begin{equation}\label{eq:logneg}
                     \ED(\omega)\le\log_2\norm{\omega^\Gamma}_1 .
\end{equation}
This logarithmic negativity bound \cite{VW} excludes positive yield for PPT states \cite{HHHbound}.

\subsection{A finite local projection that preserves the gap}\label{sec:compression}

Assume $F\omega=\omega$ and $\lambda_{\min}(\omega^\Gamma)=-\gamma<0$. We seek a finite local subspace on which the conditional state still has gap at least $\gamma$. To choose it, identify a Hilbert--Schmidt operator $Z$ with the vector $\ket Z=\sum_{ij} Z_{ij}\ket{i,j}$. For Hilbert--Schmidt $Y,Z$ we have
\begin{equation}\label{eq:vec}
  \bra Y\omega^\Gamma\ket Z
  =\Tr[\omega(Z\otimes Y^\dagger)F]=B(Z,Y^\dagger),\qquad
  B(S,T)=\Tr[\omega(S\otimes T)] .
\end{equation}
The first identity holds for any state. It follows by summing entries for finite matrices and then approximating $Y,Z$ in Hilbert--Schmidt norm, which gives operator-norm convergence of the tensor products. Cyclicity of the trace and $F\omega=\omega$ give the second identity.

Choose a unit eigenvector $\ket Z$ for $-\gamma$ and write $Z=X+\ii X'$ with $X,X'$ Hermitian. Since $B(S,T)=B(T,S)$, the cross terms cancel and
\[
 -\gamma=B(X,X)+B(X',X'),\qquad
 1=\norm X_{\HS}^2+\norm{X'}_{\HS}^2 .
\]
Each summand in the first equality is at least $-\gamma$ times the corresponding squared norm. Equality must therefore hold for each part. Choose any nonzero part, normalize it and denote it by $X$. Then
$\omega^\Gamma\ket X=-\gamma\ket X$ and $\norm X_{\HS}=1$. This extends the identical-observable criterion of T\'oth and G\"uhne \cite[Observations 1--2, Eq.~(9)]{TG}.

We retain the eigenvectors of $X$ whose eigenvalues have magnitude at least $\gamma/2$. Put
\[
 \Pi=\mathbf1_{\{|X|\ge\gamma/2\}},\qquad U=\Pi X\Pi,\qquad
 p_0=\Tr[\omega(\Pi\otimes\Pi)],\qquad u=(1+p_0)/2 .
\]
Since $\norm X_{\HS}=1$, the rank $D$ of $\Pi$ is at most $4/\gamma^2$. The operator $X\otimes X-U\otimes U$ vanishes on the range of $\Pi\otimes\Pi$. On its orthogonal complement at least one eigenvalue factor has magnitude at most $\gamma/2$ and the other at most one. Both subspaces reduce $X\otimes X$, so the loss in the correlation is at most $\gamma/2$ times the discarded probability. Thus
\begin{equation}\label{eq:cutgap}
 \Delta:=-B(U,U)\ge\gamma-\tfrac{\gamma}{2}(1-p_0)=\gamma u .
\end{equation}
Two eigenvalues of $U$ of opposite signs have product at least $-\norm U_{\HS}^2/2\ge-1/2$. Thus $\Delta\le p_0/2$, so $0<\gamma\le1/2$ and $p_0\ge\gamma/(1-\gamma)$. In particular $U$ is a finite-rank Hermitian witness. Conversely, by \eqref{eq:vec} any such witness of a negative identical-observable correlation implies NPT.

Both laboratories project onto $\Pi$, preserving coherence within its range. Conditional on joint success, the state $\tau=(\Pi\otimes\Pi)\omega(\Pi\otimes\Pi)/p_0$ has symmetric support since $\Pi\otimes\Pi$ commutes with $F$. Choose identical coordinates on the two ranges. Testing $\tau^\Gamma$ on $\ket U/\norm U_{\HS}$ in \eqref{eq:vec} gives
\begin{equation}\label{eq:condgap}
 -\lambda_{\min}(\tau^\Gamma)
 \ge \frac{\Delta}{p_0\norm U_{\HS}^2}\ge\frac{\Delta}{p_0}\ge\gamma .
\end{equation}
The argument applies also to complex $\Pi$, since we evaluate the correlation directly on the retained space.

\smallskip\noindent\textit{Why convergence alone would be insufficient.}
Fix an integer $k\ge1$ and choose $a>b>0$ with $a+b=1$ and $\sqrt{ab}=\gamma=(\ln 2)/(4k)$. Put $\ket v=\sum_{j\ge1}2^{-j/2}\ket j$. The pure state of $\sqrt a\ket{00}+\sqrt b\ket{v,v}$ has least transposed eigenvalue $-\sqrt{ab}$, the negative product of its two Schmidt coefficients. Cutting both systems to indices $0,\ldots,m$ for $m\ge1$ and normalizing gives gap $\gamma t/(a+bt^2)$ with $t=1-2^{-m}$. Since $a+bt^2-t=(1-t)(a-bt)>0$, the gap approaches $\gamma$ from below. The ceiling evaluated at this smaller gap is eventually $k+1$, even though the original bound is $k$. This loss concerns the estimate alone. The pure state is one-copy distillable. Equation~\eqref{eq:condgap} avoids that loss.

\subsection{Amplification on a finite block}

Let $P=U_+$ and $R=U_-$ be the positive and negative parts of $U$, so $U=P-R$. Set $a=B(P,P)$, $b=B(P,R)=B(R,P)$ and $c=B(R,R)$. We evaluate these quantities on the original input to include the cost of the local projection. Expanding $B(U,U)$ in \eqref{eq:cutgap} gives
\begin{equation}\label{eq:imbalance}
             2b=a+c+\Delta\ge2\sqrt{ac}+\gamma u .
\end{equation}
On $r$ copies the cross term becomes $b^r$ and the geometric mean of the diagonal terms becomes $(ac)^{r/2}$. We will compress the two tensor powers $P^{\otimes r},R^{\otimes r}$ to two filter rows by a random choice of phases. This preserves the cross term in expectation and costs at most a factor of two in the geometric mean. We first determine when $b^r>2(ac)^{r/2}$.

Write $p=\norm P_\infty$, $q=\norm R_\infty$, both positive since $b>0$. The supports of $P$ and $R$ are orthogonal, so $P/p+R/q\le\Pi$. Taking the expectation of the tensor square yields
\[
  p_0\ge \frac a{p^2}+\frac{2b}{pq}+\frac c{q^2}
     \ge \frac{2(b+\sqrt{ac})}{pq},\qquad
  pq\le\tfrac12(p^2+q^2)\le\tfrac12\norm U_{\HS}^2\le\tfrac12 .
\]
Thus $b+\sqrt{ac}\le p_0/4$ and $b-\sqrt{ac}\ge\gamma u/2\ge\gamma p_0/2$. It follows that
\begin{equation}\label{eq:finite-ratio}
 \frac{b-\sqrt{ac}}{b+\sqrt{ac}}\ge2\gamma,\qquad
 \frac{\sqrt{ac}}b\le\frac{1-2\gamma}{1+2\gamma}< e^{-4\gamma}.
\end{equation}
For $0<2\gamma<1$ the last step uses $\ln((1+x)/(1-x))>2x$ at $x=2\gamma$, by integration of $2/(1-x^2)$. At $\gamma=1/2$ the ratio is zero. For $r=\lceil(\ln 2)/(4\gamma)\rceil$ we therefore have
\begin{equation}\label{eq:strict}
  2\left(\frac{\sqrt{ac}}b\right)^r<2e^{-4\gamma r}\le1 .
\end{equation}
When $(\ln 2)/(4\gamma)$ is an integer, the second inequality is an equality and the first remains strict.

\smallskip\noindent\textit{The shared filter.}
Group \(r\) preparations by laboratory. For nonzero vectors \(x,y\in\mathcal K^{\otimes r}\) write
\(p(x,y)=\bra{x,y}\omega^{\otimes r}\ket{x,y}\). Both laboratories use the same local Kraus operator
\[
 K=\frac{\ket0\bra x+\ket1\bra y}{(\norm x^2+\norm y^2)^{1/2}} .
\]
Its Hilbert--Schmidt norm is one, so $K^\dagger K\le I$. Write $F_r$ for the swap of the two laboratories. It is the product of the $r$ pairwise swaps, so $F_r\omega^{\otimes r}=\omega^{\otimes r}=\omega^{\otimes r}F_r$. In particular the unscaled coherence \(\bra{x,y}\omega^{\otimes r}\ket{y,x}\) equals \(p(x,y)\). Partial transposition moves this entry to the \(00,11\) position. Positivity of the corresponding principal minor would require
\begin{equation}\label{eq:qubitminor}
                    p(x,y)\le\sqrt{p(x,x)p(y,y)} .
\end{equation}
To violate \eqref{eq:qubitminor} we choose independent rows with second moments $P^{\otimes r}$ and $R^{\otimes r}$. This fixes the mean of $p(x,y)$. Each diagonal term uses the same row twice, so we also need control of its fourth moment.

For a finite-rank covariance \(C=\sum_i\lambda_i\ket{e_i}\bra{e_i}\) in an orthonormal eigenbasis, let \(x=\sum_i\sqrt{\lambda_i}\xi_i e_i\), with independent uniform fourth roots of unity \(\xi_i\). Then \(\norm x^2=\Tr C\) for every draw and \(\E xx^\dagger=C\). In the fourth moment a term survives exactly when the two phase indices agree as an unordered pair with the two conjugate indices. Thus
\[
  \E[(xx^\dagger)^{\otimes2}]
    =(C\otimes C)(I+F_r)-\sum_i\lambda_i^2
                         \ket{e_i,e_i}\bra{e_i,e_i},
\]
where the subtraction corrects for coincident indices counted in both pairings. Draw \(x,y\) independently with covariances \(P^{\otimes r},R^{\otimes r}\), respectively. Both laboratories use the \emph{same} ordered pair. Taking the trace against $\omega^{\otimes r}$ and using symmetric support gives
\[
 \E p(x,x)\le2a^r,\qquad \E p(x,y)=b^r,\qquad \E p(y,y)\le2c^r.
\]
The factor two is independent of \(r\) because we assign one phase to each basis vector in the support of the covariance on the whole block \(\mathcal K^{\otimes r}\). Drawing separate vectors on each copy could cost \(2^r\). For a rank-one covariance the corresponding diagonal factor is exactly one.

Both rows lie in the tensor power of the retained subspace. The squared denominator of $K$ is $W=(\Tr P)^r+(\Tr R)^r$ for every draw. Average the unnormalized outputs on joint success, so each draw contributes with its actual success probability. The resulting operator has positive trace since $b^r>0$. After partial transposition the determinant of its $00,11$ minor is at most $(4a^r c^r-b^{2r})/W^4<0$ by \eqref{eq:strict}. A fixed choice of identical local filters also suffices. Indeed, if \eqref{eq:qubitminor} held for every draw, averaging and applying Cauchy--Schwarz would give $b^r\le 2(ac)^{r/2}$.

\subsection{Success probability and Bell overlap}

To bound the success probability of the randomized filter, we need an upper bound on $W$. Let $S=\operatorname{sgn}U$, with $S=0$ on $\ker U$. Since $\Tr(SX)=\norm U_1$, the eigenvector equation and \eqref{eq:vec} give
\[
 \gamma\norm U_1=\abs{\bra S\omega^\Gamma\ket X}
   =\abs{B(X,S)}\le \Tr[\omega(I\otimes\Pi)]\le u .
\]
Indeed $-I\otimes\Pi\le X\otimes S\le I\otimes\Pi$, and the two marginal probabilities are equal with sum $1+p_0-\Tr[\omega((I-\Pi)\otimes(I-\Pi))]$. Thus $W\le\norm U_1^r\le(u/\gamma)^r$. Counting only the two unequal-label entries and using $b\ge\gamma u/2$ from \eqref{eq:imbalance} gives
\begin{equation}\label{eq:success}
 \Pr(\text{success})\ge\frac{2b^r}{W^2}
 \ge 2\left(\frac{\gamma^3}{2u}\right)^r
 \ge 2\left(\frac{\gamma^3}{2}\right)^r .
\end{equation}
This probability includes the phase average. An individual draw violating \eqref{eq:qubitminor} need not attain it.

\smallskip\noindent\textit{Conditional Bell overlap approaching one.}
For any $r\ge1$ we can balance the two diagonal contributions to target $\ket{\Psi^+}=(\ket{01}+\ket{10})/\sqrt2$ directly. Replace $x,y$ by $\sqrt t\,x,y/\sqrt t$ for $t>0$ and recompute the normalization of $K$. Before normalization the $00$ and $11$ populations acquire factors $t^2$ and $t^{-2}$, respectively. All four entries on the span of $\ket{01},\ket{10}$ remain equal to $p(x,y)$. The overlap of the averaged success state, normalized after averaging, is therefore at least
\[
 \frac{1}{1+(t^2a^r+t^{-2}c^r)/b^r}.
\]
The infimum of $t^2a^r+t^{-2}c^r$ is $2(ac)^{r/2}$. If exactly one diagonal term vanishes, this infimum is approached as $t\to0$ or $t\to\infty$. The strict inequality in \eqref{eq:finite-ratio} ensures that some finite $t>0$ gives overlap strictly above $(1+2e^{-4\gamma r})^{-1}$ in every case. Some fixed draw with positive success probability attains at least this success-weighted average. Thus the overlap exceeds $1/2$ at the stated copy count, including the integer boundary, and can approach one as $r$ grows. Equation~\eqref{eq:success} concerns the original scaling $t=1$.

\smallskip\noindent\textit{Shared randomness.}
We can reproduce the mixed second and fourth moments used above with a short shared seed. Each covariance has rank at most $D^r$, with $D\ge2$ since $P$ and $R$ are both nonzero. By Bertrand's postulate there is a prime $\ell$ with $D^r<\ell<2D^r$. For each covariance, index an orthonormal eigenbasis of its range by distinct $j\in\mathbb F_\ell$ and take
\[
  \xi_j=\exp\big(2\pi\ii(Aj+Bj^2)/\ell\big)
\]
for two independent uniform field elements $A,B$, using independent seeds for the two rows. Character orthogonality leaves a fourth moment $\E\xi_i\xi_j\bar\xi_k\bar\xi_l$ nonzero exactly when the two pairs have equal sums and equal sums of squares in the field. Since $\ell$ is odd, their products then agree as well. Hence their unordered pairs agree, with multiplicity. The mixed second moments $\E\xi_i\bar\xi_j=\delta_{ij}$ are unchanged too. Four shared field elements, of total description length $O(r\log D)$ bits, suffice. Since $D\le4/\gamma^2$, this is $O(r\ln(2/\gamma))$ bits. The local operations may depend on the input state. The bounds cover neither state estimation nor circuit complexity.

\subsection{From a successful branch to a rate}

The following rule accounts for the cost of postselection. If an LOCC instrument on \(s\) inputs has finitely many announced outcomes \(j\), with probabilities \(p_j\) and conditional outputs \(\theta_j\), then
\begin{equation}\label{eq:sorting}
             s\ED(\omega)\ge\sum_{j:p_j>0} p_j\ED(\theta_j).
\end{equation}
Run the instrument independently on $N$ blocks and sort the outputs by outcome. For each $p_j>0$, reserve $\lfloor N(p_j-\varepsilon)\rfloor$ outputs, with $0<\varepsilon<\min_{p_j>0}p_j$. By the law of large numbers all pools meet their quotas with probability tending to one. On this event the reserved outputs in each pool are independent copies of $\theta_j$. Distil each pool of positive yield at any finite rate below $\ED(\theta_j)$ and discard the others. The joint trace-norm error is at most the sum of the finitely many errors. On a shortage, supply a fixed fallback state of the required output size, adding at most twice the shortage probability to the error. Take $N\to\infty$ and then let $\varepsilon\downarrow0$ and the rates approach their suprema. Each finite block length requires only finitely many rounds.

\begin{proof}[Proof of the equivalences and copy bound in Theorem~\ref{thm:equal}]
On symmetric support, \eqref{eq:vec} and \eqref{eq:cutgap} give the equivalence between NPT and a negative correlation for a finite-rank Hermitian observable. At the copy count in \eqref{eq:mainbounds}, \eqref{eq:strict} and the filter above give an entangled pair of qubits with positive probability. The rescaled filter attains conditional Bell overlap greater than $1/2$. Both filters act on the range of $\Pi$ in each copy, of dimension at most $4/\gamma^2$.

Every entangled two-qubit state is distillable \cite{HHHqubit}. Pooling successful blocks by \eqref{eq:sorting} therefore gives a positive rate. Conversely, at positive rate some finite protocol has a first output pair with Bell overlap greater than $1/2$, and \eqref{eq:logneg} excludes PPT inputs. This proves \eqref{eq:equal}.
\end{proof}

We record the Schmidt rank criterion for arbitrary inputs, including infinite-dimensional ones. For the finite-dimensional form see \cite{HHHbound} and \cite[Eq.~(3.4) of the preprint]{DSSST}.

\begin{lemma}[Schmidt rank criterion]\label{lem:physical}
An entangled qubit pair can be obtained with positive probability from $r$ preparations of $\omega$ if and only if $(\omega^\Gamma)^{\otimes r}$ has negative expectation on a vector of Schmidt rank at most two across the two laboratories. Positive distillable entanglement is equivalent to such a violation at some finite $r$.
\end{lemma}
\begin{proof}
Suppose a vector of Schmidt rank at most two gives a negative expectation. Project onto the spans of its local Schmidt vectors, conjugating the projection on Bob's side in the transpose basis. After partial transposition the same vector still gives a negative expectation, so the branch has positive probability and its output is NPT.

Conversely, an entangled two-qubit output is NPT \cite{HHHsep}. At fixed $r$ the same branch applied to $\omega_m^{\otimes r}$ still passes the strict negative test for all sufficiently large $m$, by trace-norm convergence before normalization. Pull the test back along the product Kraus operators of Appendix~\ref{sec:ppt}, conjugating Bob's matrices. The resulting sum of expectations is negative, so at least one term is negative. Its test vector has Schmidt rank at most two, since it is obtained by local maps from a two-qubit vector. As $\omega_m^\Gamma=Q_m\omega^\Gamma Q_m$, the same vector in the compressed subspace works on the original input. The rate assertion follows from \eqref{eq:sorting} and the first-pair argument above.\phantomsection\label{end:filter}
\end{proof}
\section{A dimension-independent yield}\label{sec:rate}

We prove the yield bound in Theorem~\ref{thm:equal}. Throughout this appendix $-\gamma<0$ is the least eigenvalue of $\omega^\Gamma$ and $T=\ln(1/\gamma)$. The qutrit example in Section~\ref{sec:examples} illustrates the cost of insisting that a long block succeed all at once. Here we pool successful outputs after each round, as in \eqref{eq:sorting}.

We first prepare a state with a small bias towards different bits. A parity check doubles the log odds in favour of different bit values. We store the eigenvector indices in quantum registers to preserve coherence and reduce their dimension after each check. We derive the tradeoff between bias and yield in one round and then choose the dimensions so that the bias grows to a constant. The main cost will be the product of the dimensions retained in successive rounds.

\subsection{Recording the sign of a negative correlation}

The aim of the first step is to obtain a bias of at least $\alpha=\gamma T/8$ while keeping both the register dimension and the input cost per success at most exponential in $T$.

Use the finite-rank observable $U$ from Appendix~\ref{sec:compression}. We have $\norm U_{\HS}\le1$ and $\Delta=-B(U,U)\ge\gamma/2$. Let $Ue_i=\lambda_i e_i$ on its range. Each laboratory applies the same filter
\[
 K e_i=\sqrt{|\lambda_i|}\,\ket{b_i}\otimes\ket i,\qquad
 b_i=\mathbf1_{\{\lambda_i<0\}},
\]
with $K=0$ on the kernel. The bit records the sign and the auxiliary register retains the eigenvector index. This makes the images of distinct eigenvectors orthogonal without measuring the sign. Since $K^\dagger K=|U|\le I$, joint success has probability $t=B(|U|,|U|)$. The bias, defined as the probability of different bits minus the probability of equal bits, is $z=\Delta/t$ by the sign convention. Indeed $t\ge\Delta>0$ by the spectral decomposition. Flip both bits with a shared fair coin and forget the coin. The unnormalized probabilities of $00,01,10,11$ are now $t(1-z)/4,t(1+z)/4,t(1+z)/4,t(1-z)/4$. Here and below the probabilities describe the diagonal entries of the bit state. The parties do not measure the bits.

\emph{Initial block.}
Take $r=\lceil tT\rceil$ independent inputs with independent coins. Require joint success on every input. Each laboratory coherently maps $\ket{b}^{\otimes r}$ to $\ket b$ for $b=0,1$, rejecting other strings and keeping all auxiliary indices. The total success probability and conditional bias are
\begin{equation}\label{eq:initial}
 s=2(t/4)^r\big[(1+z)^r+(1-z)^r\big]\ge4(t/4)^r,\qquad
 z_r=\frac{(1+z)^r-(1-z)^r}{(1+z)^r+(1-z)^r}.
\end{equation}
For $z<1$, $z_r=\tanh(r\operatorname{arctanh} z)\ge\tanh(\gamma T/2)\ge\gamma T/4$, since $rz\ge T\Delta$ and $\gamma T\le1/e$. The bound also holds when $z=1$.

\emph{Cutting off small products.}
On each auxiliary register project onto the span of index strings satisfying
\[
 \prod_{k=1}^r|\lambda_{i_k}|\ge\eta,\qquad
 \eta=\frac{\gamma}{16}(t/4)^r .
\]
The retained dimension $d_0$ is at most $\eta^{-2}$ since the squared products sum to $\norm U_{\HS}^{2r}\le1$. For each coin string, the local effect of passing the bit test but failing this cutoff is diagonal in the original eigenbasis, with entries bounded by $\eta$. Distinct surviving tuples retain distinct auxiliary indices. The effect in the opposite laboratory is bounded by the identity. Thus the loss in \emph{unconditional} joint probability is at most $2\eta$. Among successes the discarded fraction is $\delta\le2\eta/s\le\gamma/32$. The worst case is that every discarded pair had different bits. The remaining conditional bias is therefore at least
\[
 \frac{z_r-\delta}{1-\delta}\ge z_r-\gamma/32\ge\alpha,\qquad \alpha=\gamma T/8,
\]
using $T\ge\ln2$. Denote the remaining success probability by $s_*\ge s-2\eta$. Both local maps agree on each accepted branch, preserving symmetric support. Since $\gamma/2\le t\le1$,
\begin{equation}\label{eq:startcost}
 r\ln(4/t)\le Tt\ln(4/t)+\ln(4/t)\le T\ln4+T+\ln8 .
\end{equation}
Hence $\ln d_0$ and $\ln(r/s_*)$ are both $O(T)$ with absolute constants. By \eqref{eq:sorting}, the initial block contributes a fraction $s_*/r$ per original input.

\subsection{One round of amplification and compression}\label{sec:rounds}

By mixing with a locally prepared product of identical $\ket{+}\otimes\ket{1}$ vectors, where $\ket{+}=(\ket0+\ket1)/\sqrt2$, reduce the bias to $\alpha$. This also handles initial bias one. Balance the probabilities by a fresh common flip. Write them as $a,b,b,a$, so $a=(1-\alpha)/4>0$, $b=(1+\alpha)/4$ and the log odds $x=\ln(b/a)$ satisfy $x\ge 2\alpha$. In a general round $a,b$ and $x$ will denote the current values. Let $h$ be the current auxiliary dimension, allowing padding with unused coordinates.

\emph{Averaging the registers.}
We call the bit values the labels. Twirl the auxiliary register with a Haar unitary controlled by the local label. The two unitaries for labels zero and one are independent. Both laboratories use the same pair and then forget which unitaries they used. The average can be realized by a finite ensemble since it is in the convex hull of a compact set of channels in finite dimensions. Consider the diagonal blocks in the label basis. For equal labels the auxiliary state is supported on the symmetric subspace. The average is diagonal in the symmetric occupation basis by phase invariance. Permutations equalize all weights of each type, and a balanced rotation of two coordinates mixes the two types, forcing their weights to agree. Thus the normalized block is the normalized symmetric projector. For different labels the independent averages give $I/h^2$. The entire state is still supported on the symmetric subspace. In particular its matrix element between a basis string and its exchanged string equals the corresponding diagonal probability. Section~\ref{sec:family} gives the full block matrix.

\emph{Doubling the log odds.}
We use the bilateral parity check of entanglement purification \cite{BBPSSW,BDSW}, applied to the two bits while retaining the auxiliary registers, as in the recurrence for shielded two-qubit states \cite[Sec.~III]{Bae}. To control the Bell-pair yield we follow each check by a compression of these registers. Combine two independent copies by measuring the relative label parity at each laboratory. For outcome $s\in\{0,1\}$ the local map sends
\[
 \ket{i,u}\ket{j,v}\longmapsto \mathbf1_{\{j\equiv i+s\pmod{2}\}}\ket{i,u,v}.
\]
The parities match exactly when both input pairs have equal labels or both have different labels. Keeping these outcomes squares the odds without revealing either retained label. The four unnormalized label probabilities are $2a^2,2b^2,2b^2,2a^2$. Success has probability $4(a^2+b^2)\ge1/2$, the log odds are $2x$, and the new auxiliary dimension is $H=h^2$. The parties used the same map on each retained branch, so they may twirl again as above.

\emph{Reducing the dimension.}
For an integer $1\le g\le H$, Alice uses the instrument whose Kraus operators are all coordinate projections onto $g$-element subsets, scaled by $\binom{H-1}{g-1}^{-1/2}$. The effects sum to identity. Bob projects onto the subset Alice announces. The two parties identify the retained coordinates in the same order. Their maps agree up to a scalar. Summing over the subsets gives probabilities
\[
 s_{=}=\frac{g+1}{H+1}\quad\text{for equal labels},\qquad
 s_{\ne}=\frac{g}{H}\quad\text{for different labels}.
\]
Indeed, the projection retains fractions $g(g+1)/[H(H+1)]$ and $g^2/H^2$ in the two sectors for each subset before scaling. The sum of the squared scaling factors is $H/g$. Compression slightly favours equal labels, but the log odds lost are at most $\ln(1+1/g)-\ln(1+1/H)\le 1/g$. Consequently
\begin{equation}\label{eq:round}
 x'=2x+\ln(s_{\ne}/s_{=})\ge 2x-1/g,\qquad
 \text{yield of this round}\ \ge\ \frac{g}{4h^2}.
\end{equation}
Each attempt consumes two inputs. The parity check succeeds with probability at least $1/2$, and the conditional probability of successful compression is at least $g/H$ in either sector. The parties can pool outputs and forget the detailed records after each round, using \eqref{eq:sorting} for the success flag.

\subsection{Choosing the dimensions and counting Bell pairs}

\begin{proof}[Proof of the yield bound in Theorem~\ref{thm:equal}]
After $j$ rounds a loss of $1/h_j$ in the log odds amounts to a loss of $2^{-j}/h_j$ in the initial log odds. We allow a total loss of $\alpha$ in these units and divide it equally among the rounds. Choose
\[
 n=\left\lceil\log_2\frac{\ln18}{\alpha}\right\rceil,\quad
 h_0=\max\left\{d_0,\left\lceil\frac{n}{\alpha}\right\rceil\right\},
 \qquad h_j=\left\lceil\frac{n}{2^j\alpha}\right\rceil\quad(1\le j\le n).
\]
In round $j$ reduce from $h_{j-1}^2$ to $h_j$. Since $h_j\le h_{j-1}$, the prescribed compression exists. Iterating \eqref{eq:round} gives
\[
 2^{-n}x_n\ge 2\alpha-\sum_{j=1}^n2^{-j}/h_j\ge\alpha,
 \qquad x_n\ge2^n\alpha\ge\ln18 .
\]
We can now dispense with the auxiliary registers. Twirl once more and measure the auxiliary indices locally. Keep equal outcomes. For final label probabilities $a_n,b_n,b_n,a_n$, the probability of retention is
$4a_n/(h_n+1)+2b_n/h_n\ge1/h_n$. By the exchange identity the overlap of the two remaining qubits with $(\ket{01}+\ket{10})/\sqrt2$ is
\[
 \frac{e^{x_n}}{e^{x_n}+2h_n/(h_n+1)}\ge0.9 .
\]
A bit flip on Bob's side followed by an isotropic twirl and hashing \cite[Theorem~10 of the preprint]{DW} gives at least $Y=1-h_2(0.9)-0.1\log_2 3>1/3$ Bell pairs per retained pair, where $h_2$ is binary entropy in bits. Equations~\eqref{eq:sorting} and \eqref{eq:round} give
\begin{equation}\label{eq:pool}
 \ED(\omega)\ge\frac{Y s_*}{r h_n}\prod_{j=1}^n\frac{h_j}{4h_{j-1}^2}
 =\frac{Y s_*}{r\,4^n h_0^2\prod_{j=1}^{n-1}h_j}.
\end{equation}
For each $\gamma$ the number of rounds is fixed before the number of preparations tends to infinity. Thus pooling at each stage gives the product of yields in \eqref{eq:pool}.

It remains to estimate the sum of the logarithms of the intermediate dimensions. We have $n=O(T)$, $\ln h_0=O(T)$ and $2^n\alpha<2\ln18$. For $1\le j<n$ we have
\[
 h_j\le\frac{n+2\ln18}{2^j\alpha}\le C_2 e^T 2^{-j}
\]
for an absolute $C_2$. The factor $T$ gained in the initial bias absorbs the factor $n$ in the schedule. Thus
\[
 \sum_{j=1}^{n-1}\ln h_j
 \le (n-1)(T+\ln C_2)-\tfrac12 n(n-1)\ln2
 \le \frac{T^2}{2\ln2}+O(T)
\]
by completing the square. All other logarithmic costs in \eqref{eq:pool} are $O(T)$ by \eqref{eq:startcost}. Thus $\ln\ED(\omega)\ge -T^2/(2\ln2)-CT$ for an absolute $C$, with $\ln(+\infty)=+\infty$. This proves the yield assertion of Theorem~\ref{thm:equal}.\phantomsection\label{end:yield}
\end{proof}
\section{The rank-five two-qutrit family}\label{app:qutrit}

We prove Propositions~\ref{prop:qutrit} and~\ref{prop:four} for the family $\omega_x$ of Section~\ref{sec:examples}. We first give a filter for $x=1/7$ and calculate its success probability. A change of basis then identifies the qutrits with pairs of bosons and exhibits a separable operator against which we can compare the partial transpose. This gives the lower bound on the number of copies. We conclude with the one-way obstruction and a separate protocol for the two-way rate.

A finite obstruction and eventual distillability are separate issues. DiVincenzo \emph{et al.}~\cite{DSSST} and D\"ur \emph{et al.}~\cite{DCLB} found NPT states that resist distillation for any prescribed finite number of copies, with the state depending on the bound. Tabia, Chen and Hsieh \cite{TCH} give two-copy witnesses for certain one-copy-undistillable states in the family of \cite{DSSST}. Our example belongs to the symmetric two-qutrit family of \cite{SCW}.

In the construction of Watrous \cite{Watrous} group registers $1,3$ on one side and $2,4$ on the other. The two summands $R_{12}\otimes R_{34}$ and $S_{12}\otimes S_{34}$ both have support in the $+1$ eigenspace of $F_{12}F_{34}$, where $R,S$ project onto the antisymmetric and symmetric subspaces. This explains the symmetric support in local dimension nine mentioned in Section~\ref{sec:examples}.

\subsection{The 56-copy filter}\label{app:qutrit-filter}
\begin{proof}[Upper bound on the copy count in Proposition~\ref{prop:qutrit}]
Take $x=1/7$. Separate the first two levels from the third by setting $P=\diag(1,1,0)$ and $R=I-P$. With $B$ as in \eqref{eq:vec}, the correlations $B(P,P),B(P,R),B(R,R)$ are $a=10/21$, $b=3/14$ and $c=2/21$. In the filter of Appendix~\ref{sec:equal}, the row drawn from $R^{\otimes r}$ is fixed up to phase because $R$ has rank one. Its unscaled diagonal entry is exactly $c^r$. The other diagonal entry has mean at most $2a^r$, and the mean of the cross term is $b^r$. Thus only one diagonal estimate costs a factor of two. Applying Cauchy--Schwarz to the necessary condition for PPT in \eqref{eq:qubitminor} gives the sufficient condition
\[
                        (b^2/ac)^r=(81/80)^r>2 .
\]
The first integer satisfying this condition is 56. This proves $r_*(\omega_{1/7})\le56$.
\end{proof}

\smallskip\noindent\textit{What this costs.}
One row is a coherent sum over all binary strings of length 56 with independent shared phases. The other selects the all-$2$ string. Dividing both rows by $\sqrt{2^r+1}$ makes the filter a contraction. At $r=56$ the phase identity gives the mean joint success probability
\[
 \frac{2a^r-(11/42)^r+c^r+2b^r}{(2^r+1)^2}
       \simeq 3.48\cdot 10^{-52}.
\]
The subtraction uses $\sum_{i=0}^1\bra{i,i}\omega_{1/7}\ket{i,i}=11/42$. Even if every success supplied one perfect Bell pair, this procedure alone would give at most this probability divided by 56 per input, less than $6.22\cdot10^{-54}$. The rate in Proposition~\ref{prop:qutrit} comes from a separate protocol in Appendix~\ref{app:qutrit-rate}. It compares two labels at a time and pools the successes.

Two converse arguments will be needed. To prove $r_*\ge9$ we must exclude \emph{every} physical filter through eight copies, including those with different local maps. To exclude a one-way rate we must control arbitrarily many copies.
\subsection{The two-mode representation and the copy bounds}\label{app:qutrit-block}
\begin{proof}[Proof of Proposition~\ref{prop:four}]
Use $t=4x/[3(1-x)]$ and $u=4t+2t^2$ as in Proposition~\ref{prop:four}. The basis change holds throughout $0<x<1$. For the copy bounds assume $0<t<(\sqrt6-2)/2$, so $0<u<1$. After a change of basis and a positive rescaling, the partial transpose will be a difference $H-\beta J$ of separable positive operators. On vectors of Schmidt rank at most two, $H$ dominates $2tJ$. Separability lets us apply that inequality to one slot of a many-copy test while conditioning on the other slots.

\emph{The basis change.}
Write $|D_n^j\rangle$ for the normalized symmetric $n$-qubit vector of
weight $j$, and abbreviate $|D_2^j\rangle$ to $|j\rangle$ on the output.
In each laboratory use the unitary with columns
\[
 (|0\rangle+|2\rangle)/\sqrt2,\qquad
 i(|0\rangle-|2\rangle)/\sqrt2,\qquad i|1\rangle .
\]
The excluded symmetric direction $(|00\rangle+|11\rangle+|22\rangle)/\sqrt3$
maps to $(|02\rangle+|20\rangle-|11\rangle)/\sqrt3$, orthogonal to
$\mathrm{Sym}^4(\mathbb C^2)$ inside the six-dimensional symmetric two-qutrit space. The distinguished vector maps to
$|D_4^2\rangle=(|02\rangle+|20\rangle+2|11\rangle)/\sqrt6$.
The four remaining eigenvalues coincide. Thus the transformed state
divided by $\lambda=(1-x)/8$ is the operator $\sigma$ with Dicke
weights $(2,2,6t,2,2)$ in increasing order.

\emph{The upper bound.}
For the projectors onto $\{0,2\}$ and $\{1\}$ the three correlations
in $\sigma$ are $4+2t,2,4t$. The second projector has rank one, so
the phase argument of Appendix~\ref{app:qutrit-filter} needs only
\[
 2\left(\frac{(4+2t)4t}{2^2}\right)^r=2u^r<1.
\]
We need $r>\ln2/(-\ln u)$, which explains the floor plus one even at an integer threshold.

\emph{A separable comparison.}
For the converse put $\beta=(1-u)/t$ and
\[
 J=(|00\rangle\langle00|+|22\rangle\langle22|)/2,\qquad
 H=\sigma^{\Gamma_B}+\beta J .
\]
Both are separable positive operators. Indeed $H^{\Gamma_B}$ is
$(1+2t)^2/t$ times the average projector onto
$(\sqrt{1-p}|0\rangle+\zeta\sqrt p|1\rangle)^{\otimes4}$,
where the single-particle kets here denote modes, $\zeta$ is uniform
on the fifth roots of unity and $p$ independently takes the two roots
of $p(1-p)=t/(1+2t)$ with equal probability. Phase averaging
gives the five weights $(2+\beta/2,2,6t,2,2+\beta/2)$ after scaling.
Partial transposition preserves separability.

We next compute the gap and compare $H$ and $J$ on the restricted set of tests. Use the local order $0,2,1$ on both sides and write the coefficient
matrix of a vector as
\[
 M=\begin{pmatrix}A&v\\w^T&y\end{pmatrix},\qquad
 A=\begin{pmatrix}q+d&b_1\\ b_2&q-d\end{pmatrix}.
\]
With $\langle L\rangle_M=\langle\mathrm{vec}\,M|L|\mathrm{vec}\,M\rangle$
the Dicke coefficients give
\begin{align*}
 \langle J\rangle_M&=|q|^2+|d|^2,\\
 \langle H\rangle_M&=|q+2ty|^2/t+(1/t-4t)|d|^2+t(|b_1|^2+|b_2|^2)\\
 &\quad+\|v\|^2+\|w\|^2
       +4t\,\mathrm{Re}(\overline v_1 w_2+\overline v_2 w_1).
\end{align*}
In particular, on $(\ket{00}+\ket{22})/\sqrt2$ and $\ket{11}$ in the Dicke labels, the matrix of $\sigma^{\Gamma_B}$ is
$\left(\begin{smallmatrix}2+t&\sqrt2\\ \sqrt2&4t\end{smallmatrix}\right)$.
It has determinant $2(u-1)$. The remaining eigenvalues are $2-t$, $t$ with multiplicity two, and $1\pm2t$ each with multiplicity two, all positive. Scaling by $\lambda$ gives
\[
 \gamma=\frac{4\lambda(1-u)}
 {\sqrt{(2+5t)^2+8(1-u)}+2+5t} .
\]
Thus $\gamma=\Theta(1-u)$ as $u\uparrow1$. Both copy bounds in Proposition~\ref{prop:four} have order $1/(1-u)$ there.

\emph{The one-copy inequality.}
Suppose now that $\mathrm{rank}\,M\le2$. We claim
$\langle H\rangle_M\ge2t\langle J\rangle_M$.
Since $t<1/4$, after subtracting $2t|d|^2$ it suffices to show
\[
 |q+2ty|^2/t+t\|A-qI\|_{\mathrm{HS}}^2+
 (1-2t)(\|v\|^2+\|w\|^2)\ge2t|q|^2 .
\]
For $|y|\le |q|$ the first term suffices since $(1-2t)^2/t>2t$. Otherwise
$A-vw^T/y$ has rank at most one by the Schur complement, so
$s_{\min}(A)\le\|v\|\|w\|/|y|$.
The trace bound $|\Tr A|\le\|A\|_1$ gives $2|q|\le s_{\max}(A)+s_{\min}(A)$, so
\[
 \|A\|_{\mathrm{HS}}^2\ge4|q|^2-4|q|s_{\min}(A)
 \ge4|q|^2-4\|v\|\|w\|.
\]
Now $\|A-qI\|_{\mathrm{HS}}^2=\|A\|_{\mathrm{HS}}^2-2|q|^2$
and $2(1-2t)\ge4t$, proving the claim.

\emph{Passing to a block.}
Fix a vector of Schmidt rank at most two across the two full laboratories. On this vector
let $S_j$ sum the expectations of the tensors with $j$ factors $J$
and $r-j$ factors $H$ over all placements. Choose one of the $r-j$ slots carrying $H$. Expand the other operators into positive sums of projectors onto product vectors. Contraction against each of those vectors leaves Schmidt rank at most two on the selected slot. We can therefore replace its $H$ by $2tJ$ to obtain a lower bound. On summation each placement of $j+1$ copies of $J$ arises $j+1$ times, so
\[
 2t(j+1)S_{j+1}\le(r-j)S_j.
\]
For $r\beta\le2t$ the terms $\beta^j S_j$ are nonincreasing. Pairing successive terms shows that $\sum_{j=0}^r(-\beta)^j S_j\ge0$. This excludes every such negative
test on $(H-\beta J)^{\otimes r}$, including at equality. By Lemma~\ref{lem:physical} this proves the strict lower bound on $r_*$.
Finally $x=1/7$ gives $t=2/9$, $u=80/81$,
$2t^2/(1-u)=8$ and $81^{55}<2\cdot80^{55}$,
$81^{56}>2\cdot80^{56}$. Thus the left endpoint is exactly eight and the strict inequality gives $r_*\ge9$, completing the copy bounds in Proposition~\ref{prop:qutrit}. The right endpoint is 56. Figure~\ref{fig:blocks} shows how the two bounds change as $u$ approaches one.
\end{proof}

\subsection{A limitation of the comparison argument}

At $x=1/7$ no other decomposition of $W=\sigma^{\Gamma_B}$ into a difference $H'-K'$ of positive operators can improve the factor eight in the one-copy comparison. Suppose $\langle H'\rangle_M\ge c\langle K'\rangle_M$ for all matrices of rank at most two and $c>1$. In the preceding coordinates take
\[
 M_\pm=\begin{pmatrix}1&\pm1&0\\ \pm1&1&0\\ 0&0&-1/(2t)\end{pmatrix},
 \qquad M_0=(M_++M_-)/2 .
\]
Both endpoints have rank two. The formulas give $\langle W\rangle_{M_0}=-\beta$ and $\langle W\rangle_{M_\pm}=2t-\beta=7\beta$. Thus $\langle K'\rangle_{M_0}\ge\beta$. By convexity at least one endpoint has $\langle K'\rangle_{M_\pm}\ge\beta$, whence $(c-1)\beta\le7\beta$. Equality $c=8$ is achieved by $H'=H$, $K'=\beta J$. This limits the method and leaves open the first successful block size.

\subsection{Why one-way distillation fails}\label{sec:oneway}
\begin{proof}[One-way assertion of Proposition~\ref{prop:qutrit}]
We use the broadcast obstruction of Bennett \emph{et al.}~\cite{BDSW}. Suppose a third party could share the same marginal with Alice as Bob does. With messages only from Alice, she could send the same transcript to both receivers, who could run the same decoder. We first construct such an extension and then quantify the obstruction to producing a Bell pair.

Under the identical local change of basis in Appendix~\ref{app:qutrit-block}, $\omega_x$ is a mixture of the five projectors onto $\ket{D_4^j}$, $0\le j\le4$. Its central weight is $x$ and each other weight is $(1-x)/4$. For $0\le x\le3/7$ let $L_j$ be the equal mixture
of the weight-$j$ and weight-$(6-j)$ normalized six-qubit Dicke projectors.
Consider the state
\[
 \frac{3+x}{12} L_0+\frac{3-7x}{4} L_1+\frac{5x}{3} L_3 .
\]
Tracing out two qubits from a weight-$j$ projector gives weight $k$
with probability $\binom4k\binom2{j-k}/\binom6j$.
The resulting four-qubit weights are
$((1-x)/4,(1-x)/4,x,(1-x)/4,(1-x)/4)$.
Grouping the six qubits in pairs therefore gives a symmetric extension
of the transformed state to a third qutrit.

Take independent extensions for any number of inputs and broadcast Alice's messages as above. If a positive one-way rate were achievable, keeping just the first output pair would give overlap tending to one with $\ket{\Phi^+}=(\ket{00}+\ket{11})/\sqrt2$. For the two possible receivers the extended output has equal Bell overlaps. The two Bell projections on $AB$ and $AB'$ tensored with identity on the remaining qubit have sum of norm $3/2$. Indeed their ranges have orthonormal bases $\ket{\Phi^+}_{AB}\ket i_{B'}$ and $\ket{\Phi^+}_{AB'}\ket i_B$, $i=0,1$, whose cross Gram matrix is $I/2$. Each overlap is at most $3/4$ \cite{LDS}.
Since the state is symmetric under exchange, this excludes a positive one-way rate in either direction for $0\le x\le3/7$, in particular at $x=1/7$.
\end{proof}

For the 56-copy protocol each party knows its own success flag. They must compare flags to identify the jointly successful blocks. Section~\ref{sec:communication} quantifies the communication cost for another family. Appendix~\ref{app:communication} gives the proof.

\subsection{An explicit positive rate}\label{app:qutrit-rate}
\begin{proof}[Rate assertion of Proposition~\ref{prop:qutrit}]
The aim is to amplify the ratio $81/80$ while keeping a substantial fraction of the successful intermediate pairs. Return to the original qutrit basis. Use label zero for the first two levels and label one for the third. Recall $a=10/21$, $b=3/14$ and $c=2/21$ from Appendix~\ref{app:qutrit-filter}. Starting with two copies, project locally onto distinct labels, keeping their order coherent. Use the first label and the two-level index in the unique zero-labelled register as output. The weights on joint success are \(ac,b^2,b^2,ac\). Joint success has probability \(2(ac+b^2)\). Since the step consumes two copies, the fraction retained per original preparation is \(p=ac+b^2\), the odds are \(R=b^2/(ac)=81/80\) and the auxiliary dimension is \(h=2\). Here $2(ac+b^2)=23/126$ and the bias is $(R-1)/(R+1)=1/161$. The controlled twirl of Appendix~\ref{sec:rounds} therefore gives $T_{2,1/161}$.

Take two independent retained pairs and measure only the relative label parity at each laboratory. Keep matching parities and both auxiliary indices. For \(a_*=1/[2(1+R)]\), \(b_*=R a_*\), the new weights per label pair are \(2a_*^2,2b_*^2\) for equal and different labels respectively. Twirl in dimension \(H=h^2\). To reduce to \(g\le H\), Alice applies the coordinate projectors onto all size-\(g\) subsets, each scaled by \(\binom{H-1}{g-1}^{-1/2}\) so their effects sum to identity. Bob projects onto the subset announced by Alice. For equal labels the conditional success is \(s=(g+1)/(H+1)\) by the dimension of the symmetric subspace, and for different labels it is \(t=g/H\) by the product of maximally mixed states. Identical maps up to a scalar preserve swap support. Pool and twirl again. Including the two-input cost gives the simultaneous update
\[
    (p,R,h)\longmapsto
    \left(p\,\frac{s+tR^2}{2(1+R)^2},\ R^2\,t/s,\ g\right).
\]
Choose \(g=4,16,100,50,24,10,1,1,1,1\) successively. The sequence first keeps both auxiliary indices, then reduces their joint dimension until only the labels remain. Exact substitution in the update gives \(p>6\cdot10^{-16}\) and \(R/(1+R)>0.9189\). At \(h=1\) the latter is the Bell overlap after Bob flips his bit. Hashing gives more than $p/3$ Bell pairs per preparation by Appendix~\ref{sec:rate}.\phantomsection\label{end:qutrit}
\end{proof}
\section{Proofs of the rate comparisons}\label{app:ratescomparison}

We use the rate conventions of Section~\ref{sec:benchmarks}. The order of limits matters throughout. We first take the distillation limit at a fixed state and then vary its gap.

\subsection{Quadratic rates under PPT operations}\label{sec:ppt-rate}

The first two inequalities in \eqref{eq:chain} follow by enlarging the allowed operations. For conditional infidelity $\eps_n$, Wilde \cite[Theorem~5.3, Eq.~(5.19)]{Wilde} bounds $p_n(\log_2 M_n)/n$ by $(E_{\rm sq}(\rho)+\log_2(5/2)/n)/(1-\eps_n)$ for $M_n\ge2$ and $\eps_n<1$. Conditional trace-norm convergence gives $\eps_n\to0$, proving the last inequality even when success becomes rare. Lami \cite[Theorem~2]{Lami} gives the deterministic converse. To establish the three quadratic orders it therefore suffices to bound $E_{\rm PPT}$ from below and exhibit states with small $E_{\rm sq}$.

\begin{proof}[Proof of Proposition~\ref{prop:quadratic}]
\emph{Lower bound.}
Choose a rank-one minimum eigenprojector $P$ of $\rho^\Gamma$. In Schmidt coordinates, $P^\Gamma$ has eigenvalues $s_i^2$ and $\pm s_i s_j$ for $i<j$, with possible additional zeros and $\sum_i s_i^2=1$. Thus $-I/2\le P^\Gamma\le I$. Set
\[
 A=\tfrac23(I-P^\Gamma),\qquad b=\tfrac23,\qquad
 a=\Tr(\rho A)=\tfrac23(1+\gamma).
\]
Then $0\le A\le I$, $0\le A^\Gamma\le bI$ and $b<a\le1$. Lami's binary test bound \cite[Proposition~14(iv), Eqs.~(82) and~(103)]{Lami} gives $E_{\rm PPT}\ge D_{\rm bin}(a\|b)$. This uses just one negative eigenvector. The expansion follows from the second derivative $1/[b(1-b)\ln2]$ at $a=b$.

For clarity, the test also gives a direct proof. Take $b<q<a$ and let $Q_n$ accept at least $\lceil nq\rceil$ occurrences of $A$ in the product measurement $\{A,I-A\}^{\otimes n}$. Its acceptance on $\rho^{\otimes n}$ tends to one. After transposition the two effects are commuting positive operators summing to identity. In their joint eigenbasis the entries of $Q_n^\Gamma$ are upper tails of independent Bernoulli sums with parameters at most $b$. The binomial Chernoff bound gives
\[
 0\le Q_n^\Gamma\le 2^{-nD_{\rm bin}(q\|b)} I .
\]
Rains's fidelity criterion \cite[Theorem~3.1 of the preprint]{Rains} permits target rank $\lfloor 2^{nD_{\rm bin}(q\|b)}\rfloor$. Let $q\uparrow a$, including when $a=1$. This argument supplies a PPT protocol. The test alone gives no LOCC implementation of the corresponding channel.

For infinite local dimension use increasing coordinate projections on both sides. The joint probabilities $p_m$ tend to one and the gaps $\gamma_m$ of the normalized successes tend to $\gamma$, by Hilbert--Schmidt convergence of the transposed compressions as in Section~\ref{sec:ppt}. Shirokov's universal extension is the supremum over finite local compressions with their success weights \cite[Eq.~(37)]{Shirokov}. It is bounded above by the direct definition using extended conditional mutual information \cite[Proposition~3(C)]{Shirokov}. Both thus dominate $p_m E_{\rm sq}(\rho_m/p_m)$ for the unnormalized compression $\rho_m$. Apply \eqref{eq:chain} and \eqref{eq:lami} there and pass to the limit. No infinite-dimensional PPT converse is needed.

\emph{Upper examples.}
We take two qubits from a much larger symmetric pure state. Different numbers of the remaining qubits give different extensions. Averaging their conditional mutual informations will leave just two entropy differences.

Let $\Psi^+$ denote the projector onto $(\ket{01}+\ket{10})/\sqrt2$ and define
\[
 \theta_\gamma=(\tfrac12+\gamma)\Psi^+
 +(\tfrac14-\gamma/2)(\ket{00}\bra{00}+\ket{11}\bra{11}).
\]
The $00,11$ block after transposition has eigenvalues $1/2,-\gamma$, and the other two entries are positive. For $N=4k$, the two-body marginal of the balanced Dicke vector $\ket{D_N^{N/2}}$ is $\theta_{\gamma_N}$ with $\gamma_N=1/[2(N-1)]$, by sampling two sites without replacement.

Write $S_j$ for the entropy in bits of $j$ sites of this pure parent and $d_j=S_{j+1}-S_j$. Using $j$ further sites as an extension gives
$2E_{\rm sq}(\theta_{\gamma_N})\le 2S_{j+1}-S_j-S_{j+2}=d_j-d_{j+1}$.
Summing from $j=k$ to $3k-2$ and using $d_{3k-1}=-d_k$ by purity yields
\[
 E_{\rm sq}(\theta_{\gamma_N})\le\frac{d_k}{2k-1}
 \le\frac{\log_2((k+2)/(k+1))}{2k-1}=O(N^{-2}).
\]
For the second inequality, apply relative entropy data processing under removal of one site, comparing with the maximally mixed state on the symmetric subspace of $k+1$ qubits. Its marginal is maximally mixed on the symmetric subspace of $k$ qubits by unitary invariance. Thus $\log_2(k+2)-S_{k+1}\ge\log_2(k+1)-S_k$. For $\gamma_{4k+4}\le\gamma\le\gamma_{4k}$ interpolate between the two marginals. The state depends affinely on $\gamma$ and $k^{-1}=O(\gamma)$, so convexity of $E_{\rm sq}$ \cite{CW} proves the upper bound for every sufficiently small gap. Equation~\eqref{eq:chain} finishes the proof.
\end{proof}

Thus a converse valid for all PPT protocols cannot give a worst-case upper bound $o(\gamma^2)$ for LOCC. In particular it cannot establish optimality of the squared logarithm in \eqref{eq:mainbounds}.

\subsection{When the heralded bound is strict}\label{sec:heralded}

Wilde \cite[Proposition~6.2 and Eqs.~(6.28)--(6.30)]{Wilde} gives a strict comparison for ordinary PPT distillation on symmetric support, including the hashing calculation below. The $d=3$ rate appears in Lami and Regula \cite[Eq.~(S63)]{LamiRegula}. We show that the same strict inequality persists for the heralded expected rate. For $d=3,4$ consider the uniform mixture $\sigma_d$ of $(\ket{ii}-\ket{jj})/\sqrt2$ over $i<j$. Write $\xi=d^{-1}\sum_i\ket{ii}\bra{ii}$ and let $\Phi_d$ project onto $d^{-1/2}\sum_i\ket{ii}$. Then
\[
 \sigma_d=\frac{d\xi-\Phi_d}{d-1}\le L\xi,\qquad L=\frac d{d-1}.
\]
By Wilde's evaluation, $E_{\rm sq}(\sigma_d)=1$. The marginals are maximally mixed and the joint state is uniform on a subspace of dimension $d-1$. Thus hashing \cite{DW} achieves $\log_2 L$ by one-way LOCC, matching the ordinary PPT distillation rate \cite[Theorem~6.2 of the preprint]{Rains}.

We now prove the upper bound for the heralded expected rate. Suppose a PPT instrument on $n$ copies succeeds with probability $p>0$ and conditional overlap $f>0$ with a maximally entangled target of rank $M$. Its success map sends $\xi^{\otimes n}$ to a subnormalized PPT operator, whose target overlap is at most $1/M$ by partial transposition. Applying the map to $\sigma_d^{\otimes n}\le L^n\xi^{\otimes n}$ gives $pf\le L^n/M$. Hence
\[
 \frac{p\log_2 M}{n}\le \log_2 L+\frac{1/(e\ln 2)-\log_2 f}{n},
\]
using $-p\ln p\le1/e$. Letting $f\to1$ as $n\to\infty$ proves the claim without requiring $p\to1$. Here $\ED(\sigma_d)=\log_2 L<1$ and $r_*(\sigma_d)=1$ since projection onto two common indices retains a nonzero $\ket{ii}\bra{jj}$ entry and zero $\ket{ij},\ket{ji}$ populations.\phantomsection\label{end:quadratic}

\subsection{The quadratic question for LOCC}\label{sec:question}

\emph{Proof of \eqref{eq:interval}.} The lower bound follows from \eqref{eq:mainbounds}. For the upper bound, let $\Phi^\pm$ project onto $(\ket{00}\pm\ket{11})/\sqrt2$. The mixture
$\zeta_\gamma=(1/2+\gamma)\Phi^++(1/2-\gamma)\Phi^-$
has transposed spectrum $1/2,1/2,\gamma,-\gamma$. Hashing \cite{DW} attains $1-h_2(1/2+\gamma)$, matching the PPT rate for maximally correlated states \cite[Theorem~6.2 of the preprint]{Rains}. The same example and Theorem~\ref{thm:equal} give \eqref{eq:interval} when separable infinite-dimensional spaces are included.

\begin{proof}[Proof of Proposition~\ref{prop:reduction}]
\emph{Dephasing without losing the gap.}
First let the local dimension be finite. Take a Hermitian eigenmatrix $X$ of Hilbert--Schmidt norm one for the minimum eigenvalue $-\gamma$ of $\omega^\Gamma$, as in Section~\ref{sec:compression}. Choose the same eigenbasis of $X$ in both laboratories and apply the same random diagonal unitary, with independent fourth roots of unity on the diagonal. The local basis change conjugates the transpose on the second side by the conjugate unitary. Forgetting the phases removes coherences between distinct unordered index pairs. The output is a diagonal symmetric state \cite{Tura}
\[
 \sigma_M=\sum_i M_{ii}\ket{ii}\bra{ii}
 +2\sum_{i<j} M_{ij}\ket{\psi_{ij}}\bra{\psi_{ij}},\qquad
 \ket{\psi_{ij}}=(\ket{ij}+\ket{ji})/\sqrt2,
\]
where $M_{ij}=\bra{ij}\omega\ket{ij}$ in that basis. The matrix $M$ is real symmetric and entrywise nonnegative with entries summing to one. The partial transpose consists of $M$ on the span of the $\ket{ii}$ and nonnegative diagonal entries elsewhere. The vector of eigenvalues of $X$ has Rayleigh quotient $-\gamma$ for $M$ by \eqref{eq:vec}. Conversely $\sigma_M^\Gamma\ge-\gamma I$ as an average of unitary conjugates. Thus the gap is unchanged and $\ED(\sigma_M)\le\ED(\omega)$.

\emph{Accounting for the initial projection.}
In arbitrary dimension take the conditional state $\tau$ of Section~\ref{sec:compression}. Equations~\eqref{eq:cutgap} and \eqref{eq:condgap} give $\gamma_\tau\ge\gamma(1+p_0)/(2p_0)$. Hence the finite-dimensional assertion implies
\[
 \ED(\omega)\ge p_0\ED(\tau)\ge c\gamma^2\frac{(1+p_0)^2}{4p_0}\ge c\gamma^2 .
\]
This step counts failures without losing any of the proposed constant.

\emph{When the auxiliary register is unnecessary.}
For the rank-two case use the sign filter at the start of Appendix~\ref{sec:rate} with $X$ itself. Its two nonzero eigenvalues have opposite signs, so we implement the filter directly into a single bit, without creating an auxiliary register. Balance with a shared random flip. Here $t=B(|X|,|X|)$ and $z_0=\gamma/t$. Combine pairs by matching relative parities as in Section~\ref{sec:rounds}. If the current bias is $z_j$, the next bias and yield per input are
\[
 z_{j+1}=\frac{2z_j}{1+z_j^2},\qquad
 y_j=\frac{1+z_j^2}{4}=\frac{z_j}{2z_{j+1}} .
\]
Stop at the first $\ell$ with $z_\ell\ge4/5$. The recurrence doubles $\operatorname{arctanh}z_j$ whenever $z_j<1$. Since $\operatorname{arctanh}(4/5)=\ln3$, for $\ell>0$ we have $2^{\ell-1}z_0\le 2^{\ell-1}\operatorname{arctanh}z_0<\ln3$, so $2^\ell\le2\ln(3)/z_0$, also true for $\ell=0$. Symmetric support gives Bell overlap $(1+z_\ell)/2\ge0.9$. Pooling and hashing with the yield $Y>1/3$ from \eqref{eq:pool} therefore give
\[
 \ED(\omega)\ge tY\prod_{j<\ell} y_j
 =\frac{tYz_0}{2^\ell z_\ell}\ge\frac{t z_0^2}{6\ln3}\ge\frac{\gamma^2}{6\ln3}.
\]
A rank-one Hermitian matrix cannot have negative identical-observable correlation. This covers all symmetric two-qubit inputs with a negative partial transpose.
\end{proof}

\smallskip\noindent\textit{A sufficient condition in higher dimension.}
The preceding argument depends on the rank of $X$. Even at high rank the sign filter can be efficient when no eigenvalue of $X$ is too large. Let $m=\norm X_\infty$ for a unit Hilbert--Schmidt Hermitian minimum eigenmatrix, and put $R=m^2/\gamma\ge1$. For $L=\ln R$ and $T=\ln(1/\gamma)$ we have
\begin{equation}\label{eq:spread}
 \ED(\omega)\ge\frac{\gamma}{4R}
 \exp\left[-\frac{L^2}{2\ln2}-O\big((1+L)\ln(2+L)\big)\right].
\end{equation}
In particular, for any fixed $0<\eps<\sqrt{2\ln2}$ a bound $\ED\ge c_\eps\gamma^2$ holds whenever $L\le(\sqrt{2\ln2}-\eps)\sqrt{T}$. This follows by comparing logarithms for large $T$ and using Theorem~\ref{thm:equal} on the remaining compact gap interval.

To prove \eqref{eq:spread}, truncate $X$ at magnitude $\gamma/(2m)$ to obtain $V$ of rank $H\le4R/\gamma$. The discarded products have magnitude at most $\gamma/2$, so $-B(V,V)\ge\gamma/2$. Apply the sign filter of Appendix~\ref{sec:rate} to $V/m$. Its unnormalized bias is at least $1/(2R)$. Hence its success probability and conditional bias are both at least $1/(2R)$. Dilute to that bias and balance as in Section~\ref{sec:rounds}. The log odds are at least $1/R$. Twirl and apply the subset instrument once, before any pairing, with $g=\min\{H,\lceil2R\rceil\}$. This retains at least $g/H\ge\gamma/2$ of the successes. If $g<H$ the log odds decrease by at most $1/g\le1/(2R)$, and otherwise they are unchanged.

The paired rounds require only that the initial log odds be at least $2\alpha$. Here they are at least $1/(2R)$, so we can start with $d_0=g$, $\alpha=1/(4R)$ and fraction at least $\gamma/(4R)$ in place of $s_*/r$. In \eqref{eq:pool}, $n=L/\ln2+O(1)$ and $\ln h_0=O(1+L)$. Since $h_j\le(n+2\ln18)/(2^j\alpha)$, summing $\ln h_j\le L-j\ln2+O(\ln(2+L))$ proves \eqref{eq:spread}.

\smallskip\noindent\textit{The four-particle family.}
In Proposition~\ref{prop:four} the sharp copy order coexists with an upper bound $\ED(\omega_x)=O(\gamma^2)$. Indeed let $t_*=(\sqrt6-2)/2$ and $x_*=3t_* /(4+3t_*)$. At $t=t_*$ the product-state average in Appendix~\ref{app:qutrit} has $\beta=0$, so $\omega_{x_*}$ is separable. Relative entropy data processing against this state gives
\[
 \ED(\omega_x)\le D(\omega_x\|\omega_{x_*})=D_{\rm bin}(x\|x_*)=O((x-x_*)^2)=O(\gamma^2).
\]
Here $D$ is in bits. Indeed the binary test of a rank-$M$ maximally entangled output has acceptance $f$ on the actual output and at most $1/M$ on the separable comparator, giving $nD\ge f\log_2 M-h_2(f)$ on $n$ copies. The states commute and each has four equal residual weights, and $1-u$ vanishes linearly in $x_*-x$. The matching LOCC lower order for this family remains open.\phantomsection\label{end:reduction}

\subsection{What relative entropy comparisons can prove}\label{sec:comparators}

Relative entropy bounds on distillation go back to Vedral and Plenio \cite{VP} and Rains \cite{RainsBound}. Vedral \cite{Vedral} considered comparisons with bound entangled states. Blakaj \emph{et al.}~\cite[Sec.~6.1]{BHP} use correlated comparison states from a class certified to have zero distillable key. Here the comparison state need only resist extraction on the given block. We do not assume that this property survives taking tensor products.

\emph{An upper bound on the LOCC rate.} For the class $\mathcal U_n$ and the quantity $R_n$ of Section~\ref{sec:relentropy}, we have $\ED(\omega)\le\liminf_{n\to\infty}R_n(\omega)/n$. Indeed the output on any comparator has overlap at most $1/M$ with a rank-$M$ maximally entangled target. We may project onto the two local target spaces and replace failures locally within them, which can only increase the overlap. Otherwise the isotropic twirl gives a state whose partial transpose is strictly negative on the antisymmetric subspace, which contains a Schmidt-rank-two vector. This would contradict Lemma~\ref{lem:physical}. Applying the binary test from the four-particle example and taking the infimum at each $n$ proves the assertion.

\begin{proof}[Proof of Proposition~\ref{prop:comparator}]
Appendix~\ref{app:comparison} proves \eqref{eq:comparators} in finite dimensions. In infinite dimension use the projections in Section~\ref{sec:ppt} on each pair at fixed $n$. If $p_m=\Tr\omega_m$, data processing with the success flag gives $D(\omega^{\otimes n}\|\sigma_n)\ge p_m^n R_n(\omega_m/p_m)$, since the successful comparator is still in the corresponding class. Zero comparator success with positive input success gives infinite relative entropy. Take $m\to\infty$ as in Proposition~\ref{prop:quadratic}. For $\zeta_\gamma$ from Section~\ref{sec:question}, the product comparator $\zeta_0^{\otimes n}$ gives the matching upper bound without the subtractive constant.
\end{proof}

Thus comparisons against this entire class cannot disprove a quadratic LOCC guarantee.

\subsection{The cost of keeping an auxiliary register}\label{sec:twirled}

\emph{The gap and the comparison rate.} Consider the state $T_{h,\beta}$ of Section~\ref{sec:family}, obtained by the controlled twirl of Section~\ref{sec:rounds}. Relative phases eliminate coherences between distinct Hamming weights. Symmetric support fixes the $01,10$ block by exchanging the two sites. Tracing out the registers retains only a fraction $1/h$ of the unequal-bit coherence since $\Tr F_h=h$. For $h=2$ the reduced bit state has $00$ and $11$ populations $(1-\beta)/4$ and $01,10$ coherence $(1+\beta)/8$. Its partial transpose is positive for $\beta\le1/3$, exactly when $(1+\beta)/8\le(1-\beta)/4$.

To read off the gap, partially transpose the entire second laboratory. The swap on the registers becomes $h$ times the projector onto their standard maximally entangled vector. The only possibly negative block is on $00,11$ with that auxiliary vector, where the matrix is
\[
 \frac1{4h}\begin{pmatrix}1-\beta&1+\beta\\1+\beta&1-\beta\end{pmatrix}.
\]
Thus for $0<\beta\le1$ we have $\gamma=\beta/(2h)$ and $X=\diag(1,-1)\otimes I_h/\sqrt{2h}$ is a minimum eigenmatrix. Measuring $\operatorname{sgn}X$ on both sides gives unbiased signs of covariance $-\beta$. The mutual information estimate in Appendix~\ref{app:comparison} gives
\[
 1-h_2((1+\beta)/2)-1/n
 \le R_n(T_{h,\beta})/n\le 1-h_2((1+\beta)/2).
\]
For the upper bound take the product of $T_{h,0}$, obtained by twirling two identical product inputs $\ket{+}\otimes\ket1$, one in each laboratory. Only the probabilities of the two orthogonal sectors change. Here $R=1/\beta$ in \eqref{eq:spread}. Its sufficient condition covers large enough $h$ at each bias, but leaves the quadratic LOCC question open for fixed $h\ge2$ as $\beta\downarrow0$.

\emph{Proof of Proposition~\ref{prop:twirled}.} The full proof is in Appendix~\ref{app:twirled}. Sections~\ref{sec:line} and~\ref{sec:barrier} give the finite-block converse. Section~\ref{sec:cos} constructs a test satisfying Rains's criterion \eqref{eq:pptrains}. Section~\ref{sec:twirledend} combines these estimates for $T_{h,\beta}$, including the probability of success in the heralded rate. The construction gives no LOCC implementation.

\emph{Dependence on the auxiliary dimension.} The asymptotic comparison rate above has order $\beta^2$ uniformly in $h$. At $h=1$ the upper bound also holds for PPT channels. Their output on the separable comparator $T_{1,0}^{\otimes n}$ is PPT and hence has overlap at most $1/M$ with a rank-$M$ maximally entangled target. The lower bound follows from Proposition~\ref{prop:reduction}.

For $h=2$, \eqref{eq:twirled} gives quadratic order in $\beta$, equivalently in the gap $\gamma=\beta/4$. With growing $h$ the two scales separate. For $h=\lceil 1/(2\beta)\rceil$ Proposition~\ref{prop:twirled} gives
\[
 \ED(T_{h,\beta})\le E_{\rm PPT}^{\rm her}(T_{h,\beta})
 =\Theta\!\left(\frac{\beta^2}{\ln(1/\beta)}\right)=o(\beta^2).
\]
Thus the relative entropy comparison above can exceed even the heralded PPT rate by an unbounded factor. On this curve $\beta^2/(1+2\beta)<\gamma\le\beta^2$, so a quadratic LOCC bound in the gap would require only order $\beta^4$. Preserving the bias alone can lose a large fraction of the yield. For instance, padding the auxiliary of $T_{1,\beta}$ and twirling gives the growing-dimensional example deterministically, whereas Proposition~\ref{prop:reduction} gives $\ED(T_{1,\beta})\ge\beta^2/(24\ln3)$.

\emph{A bound from the Schmidt coefficients.} The test in Section~\ref{sec:cos} also gives a refinement of the lower bound in Section~\ref{sec:ppt-rate} when the negative eigenvector is spread over many Schmidt coefficients. If $\rho^\Gamma$ in finite dimension has eigenvalue $-\gamma<0$ with unit eigenvector $v$ and largest Schmidt coefficient $\mu$, then
\begin{equation}\label{eq:schmidtbound}
 E_{\rm PPT}(\rho)\ge c_0\min\left\{\frac{\gamma^2}{\mu^4},
                         \frac{\gamma}{1+\ln(1/\gamma)}\right\}
\end{equation}
for an absolute $c_0>0$, without a support assumption. Indeed $Y=(\ket v\bra v)^\Gamma/\mu^2$ has norm one by the Schmidt decomposition. Apply \eqref{eq:pptlower} with $H=1/\mu^2$ and $b=\gamma/\mu^2$, so $H/b=1/\gamma$.
\section{Relative entropy against correlated comparison states}\label{app:comparison}

To prove \eqref{eq:comparators} in finite dimensions, we construct a positive observable $W$ on an enlarged pair. On the input, the expectation of $\log_2 W$ equals the mutual information of two local signs. On every comparison state from Section~\ref{sec:relentropy}, the expectation of $W^{\otimes n}$ is at most two, regardless of correlations across pairs. This accounts for the loss of one bit.

Group the tensor factors by laboratory. Call a positive operator \emph{admissible} if no product filter on the whole block yields an entangled qubit pair. We include zero. Scaling by a positive constant and applying local isometries preserve admissibility.

\subsection{A product estimate}

For a Hermitian contraction $U=P-R$ with positive and negative parts $P,R$, set
\[
 L=P\otimes P+R\otimes R,\qquad
 C=(P\otimes R+R\otimes P)F,\qquad W=I-L+C .
\]
The swap $F$ commutes with $W$, and on symmetric support $W$ agrees with $I-U\otimes U$. On equal-sign sectors $W=I-L\ge0$. On the sum of the opposite-sign sectors $W=I+C\ge0$ since $\norm C_\infty\le1$. If either factor lies in the kernel of $U$, then $W=I$. Thus $W\ge0$ on the full space. We claim that every admissible $\sigma$ on $n$ pairs satisfies
\begin{equation}\label{eq:productw}
             \Tr\sigma W^{\otimes n}\le2\Tr\sigma .
\end{equation}

We estimate all swaps in each term of the tensor expansion together. Let $\tau$ be admissible on $k\ge1$ pairs and let $F_k$ swap the two banks. Use the same filter rows $\bra{x},\bra{y}$ on both banks, rescaling if necessary. Positivity of the $00,11$ minor after partial transpose gives
\[
 |\bra{x,y}\tau\ket{y,x}|
 \le\sqrt{\bra{x,x}\tau\ket{x,x}\bra{y,y}\tau\ket{y,y}}
\]
for the unscaled rows. Given positive $A,B$ on one bank, draw $x,y$ independently with covariances $A,B$ using the fourth roots of unity from Appendix~\ref{sec:equal}. The mean of $\ket{x,y}\bra{y,x}$ is $(A\otimes B)F_k$. The fourth moment of $x$ is bounded above by $2A\otimes A$, and likewise for $y$. Averaging the minor bound and applying Cauchy--Schwarz gives
\[
 |\Tr[\tau(A\otimes B)F_k]|
 \le 2\sqrt{\Tr[\tau(A\otimes A)]\Tr[\tau(B\otimes B)]}
 \le\Tr[\tau(A\otimes A+B\otimes B)] .
\]
In each term of $C^{\otimes k}$, $A$ is a string of $P,R$ factors and $B$ is its complementary string. As $A$ runs through all strings, so does $B$. The two diagonal sums therefore give $\Tr[\tau C^{\otimes k}]\le2\Tr[\tau L^{\otimes k}]$.

Expand $W^{\otimes n}$ according to the subset of slots carrying $C$. Contract $\sigma$ on the remaining slots against $I-L$. This positive effect is diagonal in a product basis, so the resulting operator is a nonnegative sum of local projection outcomes. It remains admissible by convexity of the separable cone. We can now replace $C$ by $L$ on the whole subset at the cost of a single factor of two. The same bound holds trivially for the empty subset. Summing gives \eqref{eq:productw} because $L+(I-L)=I$.

\subsection{Choosing the observable}

We next obtain two signs with sufficiently negative covariance. Let $X$ be a Hermitian eigenmatrix of Hilbert--Schmidt norm one for the eigenvalue $-\gamma$ of $\omega^\Gamma$. Write $p$ and $-q$ for its largest and smallest eigenvalues. Since $\Tr[\omega(X\otimes X)]=-\gamma$ by \eqref{eq:vec}, $X$ has both signs, and $(p+q)^2\le2(p^2+q^2)\le2$. Put
\[
 Y=\frac{2X+(q-p)I}{p+q},\qquad
 Vv=\sum_{a=\pm1}\ket a\otimes\sqrt{(I+aY)/2}\,v .
\]
Rescaling the extreme eigenvalues to $\pm1$ makes $Y$ a contraction and $V$ an isometry. Applying $V$ in each laboratory preserves symmetric support. Let $A,B$ be the signs read from the new registers, $m$ their common mean and $\mu=\Tr[\omega(X\otimes I)]$. Since $\E[AB]=\Tr[\omega(Y\otimes Y)]$, we obtain
\[
 \operatorname{Cov}(A,B)=-s,\qquad
 s=\frac{4(\gamma+\mu^2)}{(p+q)^2}\ge2\gamma .
\]
The probabilities of $++$, $--$ and each unequal pair are $((1+m)^2-s)/4$, $((1-m)^2-s)/4$ and $(1-m^2+s)/4$, respectively. Their nonnegativity implies $0<s\le(1-|m|)^2$, hence $|m|<1$.

Let $Z$ be the sign observable on one enlarged laboratory and take
$U=\sqrt{s}(Z-mI)/(1-m^2)$. This is a contraction since $\norm U_\infty=\sqrt{s}/(1-|m|)$. For signs $a,b$ the ratio of their joint probability to the product of their marginal probabilities is
\[
 1-\frac{s(a-m)(b-m)}{(1-m^2)^2}.
\]
This is the eigenvalue of $I-U\otimes U$ on the corresponding sign sector. Since $W$ agrees with this operator on symmetric support, the expectation of $\log_2 W$ on the enlarged input is exactly the classical mutual information $I(A;B)$. A zero ratio has zero input probability.

Apply the isometries to all $n$ pairs of both $\omega^{\otimes n}$ and a comparison state $\sigma_n\in\mathcal U_n$. Measure $W^{\otimes n}$ and denote the respective probabilities of the eigenvalues $w_j$ by $P_j,Q_j$. Nonnegativity of the relative entropy of $P$ with respect to the normalized weights $Q_jw_j$ gives
\[
 D(P\|Q)\ge\sum_j P_j\log_2 w_j-\log_2\sum_j Q_jw_j .
\]
For zero eigenvalues use $w_j+\varepsilon$ and pass to the limit. Independence gives $nI(A;B)$ for the first term. The enlarged comparator is admissible, so \eqref{eq:productw} bounds the second logarithm by one. Data processing gives
\[
 D(\omega^{\otimes n}\|\sigma_n)\ge nI(A;B)-1 .
\]

It remains to show that at fixed $s$ the unbiased signs minimize this mutual information. Write $I_m(s)=I(A;B)$ for the binary law above. Differentiating at fixed $m$ gives $I_m(0)=I_m'(0)=0$ and, in the interior,
\[
 4\ln(2)\,I_m''(s)
 =\frac1{(1+m)^2-s}+\frac1{(1-m)^2-s}+\frac2{1-m^2+s}
 \ge\frac4{1-s^2}.
\]
Indeed the first two terms sum to $2a/(a^2-4m^2)$ with $a=1+m^2-s\le2$, which is at least $2/(1-s)$ by cross multiplication. The last term is at least $2/(1+s)$. The right side equals $4\ln(2)\,I_0''(s)$. Integrating twice and using continuity at the endpoints gives $I_m(s)\ge I_0(s)=1-h_2((1+s)/2)\ge1-h_2(1/2+\gamma)$. This proves \eqref{eq:comparators}. The measurement of $W^{\otimes n}$ in this argument is a relative entropy test. It need not be implementable by LOCC.\phantomsection\label{end:comparison}
\par
\begingroup
\setlength{\abovedisplayskip}{7pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{7pt plus 2pt minus 2pt}
\section{PPT distillation for the twirled family}\label{app:twirled}

We prove Proposition~\ref{prop:twirled} by testing for a maximally entangled output. For the converse, we vary the input along a complex line and combine two bounds on the resulting polynomial to obtain the logarithmic loss in \eqref{eq:twirled}. For achievability, cancellation at several scales keeps the norm of the transposed test small.

Write $b=\beta$, $s=b/(2h)$, $p=(1+b)/2$ and $q=(1-b)/2$. Here $s$ is the gap of $T_{h,b}$. We take the distillation limit at fixed $h,b$ before the small-bias limit. The estimates are uniform in $h$.

\subsection{Testing a line of inputs}\label{sec:line}
Let $\Phi_K$ project onto the standard maximally entangled vector of Schmidt rank $K$. For a channel $\Lambda$ on $n$ copies, the effect $Q=\Lambda^*(\Phi_K)$ has acceptance probability equal to the output overlap. By the fidelity criterion of Rains \cite[Theorem~3.1 of the preprint]{Rains}, a completely PPT-preserving $\Lambda$ gives
\begin{equation}\label{eq:pptrains}
 0\le Q\le I,\qquad \norm{Q^\Gamma}_\infty\le1/K .
\end{equation}
The second inequality follows by applying the unital positive adjoint of $\Gamma_{\rm out}\Lambda\Gamma_{\rm in}$ to $\Phi_K^\Gamma=F_K/K$. Both inequalities hold on the entire input space, including outside symmetric support.

Conversely, if $K\ge2$ and $Q$ satisfies \eqref{eq:pptrains}, prepare $\Phi_K$ on acceptance and $(I-\Phi_K)/(K^2-1)$ on rejection. After conjugation by partial transposes, the coefficients of the two output swap eigenspace projectors are the functionals with operators $(I\pm K Q^\Gamma)/[K(K\pm1)]$. These operators are positive by \eqref{eq:pptrains}, so the conjugated map is completely positive. This realizes the desired overlap.

\smallskip\noindent\textit{A complex variable.} We vary the equal-bit sector by moving weight from the symmetric to the antisymmetric auxiliary subspace. Put $E=\ket{00}\bra{00}+\ket{11}\bra{11}$ and $\sigma_\pm=(E/2)\otimes(I\pm F_h)/[h(h\pm1)]$. Define
\[
 \rho(z)=T_{h,b}+\tfrac b2(z-1)(\sigma_- -\sigma_+),\qquad
 f(z)=\Tr[Q\,\rho(z)^{\otimes n}].
\]
The input of interest is $\rho(1)$. For $1\le x\le1/b$ the weights of $\sigma_+$ and $\sigma_-$ are $(1-bx)/2$ and $b(x-1)/2$, respectively. Both are nonnegative, so $\rho(x)$ is a state and $0\le f(x)\le1$ on this entire interval.

The second bound uses the partial transpose for complex $z$. Let $\Phi_h$ denote the auxiliary maximally entangled projector. Partial transpose sends $F_h$ to $h\Phi_h$ and $\ket{01}\bra{10}+\ket{10}\bra{01}$ to $\ket{00}\bra{11}+\ket{11}\bra{00}$. Thus $\rho(z)^\Gamma$ is scalar on four orthogonal spaces. On the ranges of $E\otimes(I-\Phi_h)$ and $(I-E)\otimes I$, followed by the two lines $(\ket{00}\pm\ket{11})\otimes\operatorname{ran}\Phi_h$, its respective \emph{traces} are
\begin{equation}\label{eq:pptmasses}
 A=q(1-1/h)+2s(z-1),\qquad p,\qquad B=1/(2h)-s(z-1),\qquad -sz .
\end{equation}
At $z=1$ the sole negative eigenvalue is $-s$. The orthogonal decomposition gives trace norm $|A|+p+|B|+s|z|$ even for complex $z$. Transposing both factors under the trace and using trace duality with \eqref{eq:pptrains} gives
\[
 K|f(z)|=K\left|\Tr[Q^\Gamma(\rho(z)^\Gamma)^{\otimes n}]\right|\le\norm{\rho(z)^\Gamma}_1^n .
\]

\subsection{The logarithmic loss}\label{sec:barrier}
We use the maximum principle twice. The first application bounds the polynomial on a fixed circle in terms of its unknown maximum on $[0,1]$ and the bound on $[1,1/b]$. The second controls this maximum using the negative axis.

Suppose $b\le1/512$ and set $L=1/(8b)\ge64$. Define
\[
 V(z)=\frac{\ln(K|f(z)|)}{ns},\qquad R=\frac{\ln K}{ns},
 \qquad M=\max\{R,\sup_{0\le x\le1}V(x)\}.
\]
Take $f(1)>0$, since the logarithmic estimate is vacuous otherwise. The function $V$ is subharmonic, with value $-\infty$ at zeros of $f$. Since $V\le R$ on $[1,L]$, we have $V\le M$ on $[0,L]$. For $z=r e^{\ii\theta}$, $r\le L$, we claim
\begin{equation}\label{eq:pptcurv}
 V(z)\le s^{-1}(\norm{\rho(z)^\Gamma}_1-1)\le 3r(1+\cos\theta).
\end{equation}
The first inequality follows from the trace norm bound and $\ln t\le t-1$. For the second, \eqref{eq:pptmasses} gives $\operatorname{Re} A\ge3/32$, $\operatorname{Re} B\ge7/(16h)$ and $sr\le1/(16h)$ even for $b\le1/8$. The four traces sum to one. Subtracting their real parts from their moduli and rationalizing the differences for $A,B$ gives the middle expression as
\[
 r(1+\cos\theta)
 \left[1+sr(1-\cos\theta)\left(\frac4{|A|+\operatorname{Re} A}+\frac1{|B|+\operatorname{Re} B}\right)\right].
\]
The bracket is at most $1+4/3+1/7<3$ for $h\ge2$. In particular $V\le0$ on $[-L,0]$.

\smallskip\noindent\textit{A harmonic upper bound.} Near the negative axis the bound in \eqref{eq:pptcurv} vanishes quadratically in the angle. We use it directly in a narrow sector and construct a harmonic majorant elsewhere. Put $\ell=16+\ln(L/r)$ for $0<r\le L$. In the open region $0<r<L$, $0<\theta<\pi-8/\ell$ use the principal logarithm and the harmonic function
\[
 G(z)=4096\,\operatorname{Im}\frac{z}{16+\log(L/z)-\ii}
   =4096r\,\frac{\ell\sin\theta+(\theta+1)\cos\theta}{\ell^2+(\theta+1)^2}.
\]
Here $2048 r/\ell^2\le G\le4096 r/\ell$. For $\theta\le\pi/2$ the numerator of the fraction is at least $\sin\theta+\cos\theta\ge1$. Otherwise it is at least $\ell\sin(8/\ell)-(\pi+1)>1$, using $\sin v\ge5v/6$ on $[0,1/2]$. The denominator is at most $2\ell^2$. The upper bound follows from the complex modulus.

On $r=L$ we have $G\ge8r$, which dominates \eqref{eq:pptcurv}. For $\pi-8/\ell\le\theta\le\pi$, the inequality $1-\cos t\le t^2/2$ gives $V\le96r/\ell^2$. Thus $G$ also dominates $V$ on the curved boundary $\theta=\pi-8/\ell$. On the positive axis $V\le M$. Truncate the region at $r=\eta>0$. On the inner arc $V-M-G\le6\eta$ by \eqref{eq:pptcurv}, since $M,G\ge0$. The subharmonic maximum principle and then $\eta\downarrow0$ give $V\le M+G$.

Including the omitted sector gives $V\le M+4096r/\ell$ in the closed upper half-disk away from zero. Reflection gives the same bound below since $f$ is a polynomial real on a real interval. At $r=64$ (on the outer boundary if $b=1/512$), $\ell=\ln(1/b)+16-\ln512\ge\ln(1/b)$. Thus
\[
 V\le M+\eps_b\quad (|z|=64),\qquad \eps_b=2^{18}/\ln(1/b).
\]

\smallskip\noindent\textit{Removing the unknown maximum.} In the disk of radius $64$ slit along $[-64,0]$, $H(z)=\sqrt2\,\operatorname{Re}[(z/64)^{1/4}]$, with principal power, is harmonic. Its boundary values are nonnegative on both sides of the slit and at least one on the circle, since $\cos(\theta/4)\ge1/\sqrt2$ for $|\theta|\le\pi$. On the slit $V\le0$ by \eqref{eq:pptcurv}. Truncating again at $r=\eta$ and using $V\le6\eta$ there gives $V\le(M+\eps_b)H$ by the maximum principle as $\eta\downarrow0$.

Since $H\le1/2$ on $[0,1]$ and $V(0)\le0$, we have $\sup_{[0,1]}V\le(M+\eps_b)/2$. If $M>R$, then $M\le(M+\eps_b)/2$ forces $R<M\le\eps_b$, and $f(1)\le1$ suffices. If $M=R$, use $R+\ln f(1)/(ns)=V(1)\le(R+\eps_b)/2$. In either case
\begin{equation}\label{eq:pptfinite}
 \boxed{\quad \ln K+2\ln f(1)\ \le\ \frac{2^{18}ns}{\ln(1/b)} .\quad}
\end{equation}
This estimate holds at every block length.

\subsection{A PPT test at several scales}\label{sec:cos}
We now turn to achievability. In this subsection $\rho$ is any finite-dimensional input and $b$ denotes a general test bias. Let $Y$ be a Hermitian contraction satisfying $Y^\Gamma=H P$ for an orthogonal projector $P$ and $H\ge1$. If $\Tr(\rho Y)=-b$ with $0<b\le1$, we will show that
\begin{equation}\label{eq:pptlower}
 E_{\rm PPT}(\rho)\ge\frac{\lambda b}{8\ln2},\qquad
 J=\lfloor \log_2(1+H/b)\rfloor,\qquad
 \lambda=\frac1{1024}\min\left\{b,\frac1{H(J+1)}\right\}.
\end{equation}
Our test accepts sample means close to $-b$ with high probability. Its partial transpose has at most $n+1$ distinct eigenvalues, indexed by the number of factors in $\operatorname{ran}P$. We choose a product of cosine powers so that each eigenvalue is exponentially small by cancellation at one of the scales.

\smallskip\noindent\textit{The effect.} For $j=0,\ldots,J$ set $a_j=2^jb$ and $k_j=2\lceil n(\lambda b+1024H\lambda^2 a_j)/2\rceil$. Since $\sum_j1/a_j\le2/b$ and rounding adds less than two to each exponent, for $n\ge4/(\lambda b)$ we have
\[
 W=\sum_j\frac{k_j}{n a_j}
 \le2\lambda+1024H\lambda^2(J+1)+\frac4{nb}\le4\lambda.
\]
To define $Q_n$, perform the binary measurement $(I+yY)/2$, $y=\pm1$, on each copy. Given the sample mean $\bar y$, accept with probability
\[
 g(\bar y)=\prod_{j=0}^J \cos^{k_j}\!\left(\frac{\bar y+b}{a_j}\right).
\]
The exponents are even, so $0\le Q_n\le I$. On $\rho^{\otimes n}$ we have $\E(\bar y+b)^2\le1/n$. Bounding $1-g$ by the sum of the individual losses and using $1-(1-\sin^2 v)^{k/2}\le(k/2)\sin^2 v\le k v^2/2$ for even $k$ gives acceptance at least $1-\sum_j k_j/(2na_j^2)\ge1-W/(2b)\ge1-2\lambda/b$.

\smallskip\noindent\textit{Transposed eigenvalues.} To expand the cosines, introduce independent uniform signs $\xi_{jm}$ and set $U=\sum_{j,m}\xi_{jm}/(n a_j)$, with $0\le j\le J$ and $1\le m\le k_j$. Then $|U|\le W$ and $g(\bar y)=\E\exp(\ii n(\bar y+b)U)$. Summing over the binary outcomes on each factor and transposing gives
\[
 Q_n^\Gamma=\E\left[e^{\ii nb U}(\cos U\,I+\ii H\sin U\,P)^{\otimes n}\right].
\]
On a tensor eigenspace with $l$ factors in $\operatorname{ran}P$, extract the phase $e^{\ii H U}$ from each of these $l$ factors. The eigenvalue becomes
\[
 \E\left[e^{\ii n x U}G(U)\right],\qquad x=b+Hl/n,\quad
 G(v)=(\cos v)^{n-l}\big[(\cos v+\ii H\sin v)e^{-\ii H v}\big]^l.
\]
Choose $j=j(l)=\lfloor \log_2(x/b)\rfloor$. Since $b\le x\le b+H$, we have $0\le j\le J$ and $1\le x/a_j<2$, including $x=b+H$ when $x/b$ is a power of two. Averaging one sign at this scale in $e^{\ii n x U}$ gives a factor $\cos(x/a_j)$ of modulus at most $2/3$ by monotonicity of cosine on $[1,2]$ and the endpoint bounds $\cos1\le13/24$, $\cos2\ge-19/45$ from the alternating series.

For a monomial of $U^m$, at least $(k_j-m)_+$ signs at scale $j$ are absent. Condition on all other signs and average the absent ones independently. The absolute coefficients of $U^m$ sum to $W^m$, so even when $m>k_j$,
\[
 \left|\E[e^{\ii n x U}U^m]\right|\le(2/3)^{(k_j-m)_+}W^m\le(2/3)^{k_j}(3W/2)^m .
\]

\smallskip\noindent\textit{Bounding the remainder.} Extracting the phase removed the linear term in each factor of $G$. For $A\in\{0,H\}$ and $a=\max(1,A)$, the series of $(\cos v+\ii A\sin v)e^{-\ii Av}$ starts with $1+(A^2-1)v^2/2$. Convolution bounds the modulus of its degree-$m$ coefficient by $(2a)^m/m!$. At $r=6\lambda$ we have $ar\le6/1024$, so the sum of absolute coefficients weighted by $r^m$ is at most $1+2a^2r^2$. Indeed the quadratic term contributes at most $a^2r^2/2$ and the higher terms at most $(2ar)^3/[6(1-2ar)]$.

Writing $G(v)=\sum_m c_m v^m$, absolute convergence and the sign estimate bound the transposed eigenvalue by $(2/3)^{k_j}\sum_m |c_m|(3W/2)^m$. Multiplying the absolute series and using $3W/2\le6\lambda$ gives
\[
 \norm{Q_n^\Gamma}_\infty\le
 \max_{0\le l\le n}\left(\frac23\right)^{k_{j(l)}}\exp\!\left(72\lambda^2(n+lH^2)\right)
 \le e^{-n\lambda b/4}.
\]
Indeed $lH^2=nH(x-b)\le2nHa_j$ for $j=j(l)$. Using $\lambda\le b/1024$ gives
\[
 72\lambda^2(n+lH^2)
 \le \frac{72}{1024}n\lambda b+144nH\lambda^2a_j
 \le \frac{144}{1024}k_j .
\]
Finally $\ln(3/2)=2\operatorname{arctanh}(1/5)>2/5>1/4+144/1024$ and every $k_j\ge n\lambda b$.

\smallskip\noindent\textit{Vanishing error.} At fixed $n$, repeat the test on $m$ independent blocks of $n$ copies. Accept if at least $\lceil m/2\rceil$ tests pass. The law of large numbers gives acceptance tending to one since $1-2\lambda/b>1/2$. For $\delta=e^{-n\lambda b/4}$, the transposed pass and fail effects have norms at most $\delta$ and $1+\delta\le2$, respectively. Each accepted string contains at least $m/2$ passes, and there are at most $2^m$ strings. The triangle inequality therefore bounds the norm of the transposed threshold effect by $4^m\delta^{m/2}$. Fix $n$ with $n\lambda b/8>\ln4$ and let $K$ be the largest power of two at most $4^{-m}\delta^{-m/2}$. Then $K\ge2$ for large $m$ and rounding costs less than one Bell pair per run.

Apply \eqref{eq:pptrains} to the threshold effect as a whole. For acceptance probability $p_m$, the channel of Appendix~\ref{sec:line} has trace-norm error $2(1-p_m)\to0$ because the rejection output is orthogonal to $\Phi_K$. The measurement defining $Q_n$ need not be local. With $N$ input copies, use $m=\lfloor N/n\rfloor$ blocks and discard the remainder. At fixed $n$, $\log_2 K/N$ tends to $\lambda b/(8\ln2)-\ln4/(n\ln2)$ as $N\to\infty$. Taking the supremum over such $n$ gives \eqref{eq:pptlower}.

\subsection{Completing the proof of Proposition~\ref{prop:twirled}}\label{sec:twirledend}
\smallskip\noindent\textit{Lower bound.} Return to $T_{h,b}$. Use $Z=\operatorname{diag}(1,-1)\otimes I_h$ and $Y=(Z\otimes Z)F$, with $F$ the full swap. Then $Y$ is a Hermitian unitary and $Y^\Gamma=\ket{Z}\bra{Z}$ in vectorized notation. Since $\norm Z_{\HS}^2=2h$, we have $H=2h$. Symmetric support gives $\Tr(T_{h,b}Y)=q-p=-b$. For $h\le\lceil2/b\rceil$ we have $J+1=O(\ln(1/b))$, so \eqref{eq:pptlower} gives the claimed lower bound.

For $h>g=\lceil2/b\rceil$, first reduce the auxiliary dimension to keep the number of scales of order $\ln(1/b)$. For each $g$-element subset $S$ Alice uses the Kraus operator $\binom{h-1}{g-1}^{-1/2}\Pi_S$ on her auxiliary register, where $\Pi_S$ is the coordinate projector. The effects sum to identity because each coordinate belongs to $\binom{h-1}{g-1}$ subsets. Bob projects onto the subset she announces. The retention probabilities for equal and different bits are $(g+1)/(h+1)$ and $g/h$, respectively, by the projector traces in Appendix~\ref{sec:rate}. Success thus has probability at least $g/h$. The conditional log odds of different versus equal bits satisfy
\[
 2\operatorname{arctanh} b+\ln\frac{g(h+1)}{h(g+1)}
   \ge2b-1/g\ge3b/2\ge 2\operatorname{arctanh}(b/2).
\]
The last step follows by integrating $(1-x^2)^{-1}$ up to $b/2\le1/8$. Thus the retained bias is at least $b/2$. The projections agree up to scale and preserve symmetric support. Twirl and dilute with $T_{g,0}$ to obtain $T_{g,b/2}$. The successful inputs are independent after sorting by the success flag. A fixed quota below the mean, with a product output on shortage as in \eqref{eq:sorting}, gives a trace-preserving PPT protocol. Applying the preceding case at bias $b/2$ gives $\Omega((g/h)b^2/\ln(1/b))=\Omega(b/[h\ln(1/b)])$.

\smallskip\noindent\textit{Upper bound and heralding.} We prove both upper bounds for the heralded rate, which includes the ordinary rate by taking success probability one. Let $p_n$ be the probability of success, $K$ the fixed target Schmidt rank on success, and $F_n\to1$ its conditional overlap. We count $p_n\log_2 K$ per block. The entire instrument, including failure, is completely PPT-preserving. Replacing failure by a fixed product state gives a channel of the same kind with overlap $f(1)\ge p_n F_n$. For $p_n F_n>0$ and $b\le1/512$, applying \eqref{eq:pptfinite} and multiplying by $p_n\le1$ gives
\[
 p_n\ln K\le\frac{2^{18}ns}{\ln(1/b)}
       -2p_n\ln p_n-2p_n\ln F_n .
\]
The last two terms are $O(1)$ as $n\to\infty$, even if $p_n\to0$, since $-p_n\ln p_n\le1/e$. Zero success contributes zero rate. For $1/512<b\le1/4$ the same rate order follows from $Kp_nF_n\le(1+2s)^n$ by \eqref{eq:pptmasses} and \eqref{eq:pptrains}, since $\ln(1/b)$ is bounded in this range. This proves the claimed logarithmic upper bound for both rates.

The state $T_{h,0}$ is separable. The equal- and unequal-bit sectors in $T_{h,b}$ are orthogonal with the same conditional states at both biases. Thus $D(T_{h,b}\|T_{h,0})=1-h_2((1+b)/2)=O(b^2)$ in bits, where $h_2$ is binary entropy. The output test $\Phi_K$ accepts the comparator with probability at most $1/K$ by \eqref{eq:pptrains}. If the actual acceptance is $a\ge p_nF_n$, binary data processing for the deterministic completion gives
\[
 nD(T_{h,b}\|T_{h,0})\ge a\log_2K-h_2(a)\ge p_n F_n\log_2 K-1.
\]
Together these upper bounds and the ordinary PPT construction prove Proposition~\ref{prop:twirled}.\phantomsection\label{end:twirled}
\par
\endgroup
\section{Proofs of the communication bounds}\label{app:communication}

We use the extensions and communication model of Section~\ref{sec:communication}. The first proof shows that symmetric support turns a constraint on cross pairs into one on every pair. The second uses the resulting extensions to bound the overlap on transcripts with few return messages.

\subsection{Exact extendibility and one-way distillation}\label{sec:extensions}

For $h=1$ the threshold at $(\ell,k)=(1,2)$ also follows from the two-qubit extension criterion of Chen \emph{et al.}~\cite[Theorem~1]{CJKLZ}. Indeed the determinant is zero, the marginal purity is $1/2$ and the joint purity is $(3+2\beta+3\beta^2)/8$. The counting argument below treats all auxiliary dimensions and all group sizes.

\begin{proof}[Proof of Proposition~\ref{prop:extensions}]
Averaging over permutations within each group allows us to assume invariance under those permutations. It suffices to treat $n=1$. From any extension of the power keep just the first copy at each site. Conversely take $n$ independent extensions and group the registers at each site.

\emph{Necessity.}
Let $\tau$ be an extension of one copy. For each cross pair the antisymmetric projector $P^-_{ij}$ on the two whole sites has expectation zero by symmetric support. Hence $P^-_{ij}\sqrt\tau=0$. The cross transpositions generate all permutations of the $m$ sites, so the range of $\tau$ lies in $\Sym^m(\C^2\otimes\C^h)$. In particular \emph{every} pair has marginal $T_{h,\beta}$. Measuring the bits gives $j(m-j)$ disagreeing unordered pairs on a string of weight $j$. Thus
\[
 \binom m2\frac{1+\beta}{2}=\E[j(m-j)]\le\lfloor m^2/4\rfloor .
\]

\emph{Sufficiency.}
For equality take the Dicke state $\ket{D_m^{\lfloor m/2\rfloor}}$ and apply a common fair bit flip. The flip balances the two equal-bit probabilities even for odd $m$. Every pair now has probabilities $(1-b_m)/4$ for each equal string and $(1+b_m)/4$ for each unequal string. Append the same pure auxiliary vector at each site and apply the controlled twirl of Section~\ref{sec:rounds}, using the same two independent Haar unitaries at \emph{all} sites. The twirl gives the normalized symmetric auxiliary projector on equal labels and $I/h^2$ on different labels. Relative phases remove coherences between distinct weights. Symmetric support fixes the $01,10$ block to be $(1+b_m)F_h/(4h^2)$, giving $T_{h,b_m}$. Starting from $\ket{+}^{\otimes m}$ instead gives $T_{h,0}$. Mixing the two extensions with weights $\beta/b_m$ and $1-\beta/b_m$ proves sufficiency.

\emph{One-way rates.}
For $\ell=1$ the largest admissible $k$ at $\beta>0$ is the largest odd integer at most $1/\beta$. In particular $k=2$ and $k=3$ have the same threshold $1/3$. The broadcast argument of Section~\ref{sec:oneway} therefore gives zero one-way yield up to and including this endpoint, in either direction by exchange. The gap $\beta/(2h)>0$ gives positive two-way yield by Theorem~\ref{thm:equal}.
\end{proof}

Failure of the extension test above $1/3$ does not determine the one-way rate. The entire set of admissible $(\ell,k)$ is independent of $h$. Yet at the same small bias, $h=1$ gives two-way yield of order $\beta^2$ and $h=\lceil1/(2\beta)\rceil$ gives $o(\beta^2)$ by Section~\ref{sec:twirled}. Thus these extension thresholds alone cannot decide the quadratic two-way question for $h=2$.

\subsection{Feedback in an interactive protocol}\label{sec:feedback}

\begin{proof}[Proof of Proposition~\ref{prop:feedback}]
\emph{Guessing the return messages.}
It suffices to prove the one-way estimate with $c=0$ on $T_{1,\beta}$. Indeed the shared random isometries of Section~\ref{sec:extensions} produce $T_{h,\beta}$ from it without communication. To simulate an interactive protocol, guess $c$ return bits uniformly in advance. Alice uses the guesses, sending her entire transcript to Bob. Bob can then perform his operations, checking the guesses. They stop before a further return bit would be needed. On a mismatch Bob alone can substitute a fixed output. All such branches contribute nonnegative overlap. On a given public path the two laboratories' operations commute with one another. Each eligible path with $j\le c$ return bits thus contributes its original overlap times $2^{-j}\ge2^{-c}$. This proves the reduction.

We use overlapping choices of receivers as in the channel converse of Kondra et al.\ \cite[Sec.~III]{Kondra}. Here averaging over $k$ receivers at each site gives a polynomial to which we apply the three-circles theorem.

\emph{A polynomial bounding the overlap.}
We may take each output space to have dimension $M$. Projecting locally onto the target support and replacing the complementary outcome by a fixed state in that support cannot decrease the overlap on any transcript.

Condition on Alice's one-way transcript, including the shared randomness. Let $\ket\psi$ purify her output $A$ and the $n$ groups of $k$ receiver qubits, using independent extensions from Proposition~\ref{prop:extensions} before Alice acts. Write $B$ for the first receiver's $n$ qubits. At group $i$ let $P_i$ project onto the symmetric subspace of its $k$ qubits. Alice's operations preserve $P_i\ket\psi=\ket\psi$. Write Bob's decoding isometry as $V:B\to B'\otimes D$, where $A,B'$ have dimension $M$. For the unit target vector $\ket\Phi$ choose a unit vector $\ket\eta$ along $(\bra\Phi\otimes I)V\ket\psi$ on the remaining registers, including $D$. A zero projection is trivial. Set
\[
 \ket\phi=V^\dagger(\ket\Phi\otimes\ket\eta),\qquad
 p(z)=\bra\phi\prod_{i=1}^n[P_i+z(I-P_i)]\ket\phi .
\]
We keep $\phi$ unnormalized. Since $\psi$ lies in the range of the projection $\prod_i P_i$, the conditional overlap satisfies
\[
 \|(\bra\Phi\otimes I)V\ket\psi\|^2
 =|\langle\phi|\psi\rangle|^2
 \le \Big\|\Big(\prod_i P_i\Big)\ket\phi\Big\|^2=p(0).
\]
Also $|p(z)|\le1$ on $|z|\le1$ since each factor is a contraction and $\|\phi\|\le1$.

\emph{Swapping receivers.}
At each group $\phi$ is symmetric in the last $k-1$ receivers, since neither the target projection nor $V$ acts there. On this subspace $P_i=(I+(k-1)U_i)/k$, where $U_i$ averages the swaps of the first qubit with one of the others. This follows by partitioning the permutation average according to the image of the first qubit. We claim that any product $S$ of such swaps, one in each of $n-j$ groups and identity elsewhere, satisfies
\[
 \big|\bra\phi S\ket\phi\big|\le 2^j/M .
\]
Indeed let $C$ be the register of the $n-j$ partners, and split $B$ into its $j$ untouched qubits and a copy of $C$. For each basis string $u$ on the untouched qubits put $X_{tu}=(\bra u\otimes I)V^\dagger(\ket t\otimes I_D):D\to C$ in the target Schmidt basis. Then $\sum_t X_{tu}X_{tu}^\dagger=I_C$ since $V^\dagger V=I_B$. Expanding the target, $M\bra\phi S\ket\phi$ is the sum over $t,u$ of
\[
 \bra\eta(X_{tu}^\dagger\otimes I_C)F_{CC}(X_{tu}\otimes I_C)\ket\eta
 =\bra\eta(I_D\otimes X_{tu})F_{DD}(I_D\otimes X_{tu}^\dagger)\ket\eta ,
\]
where the subscripts denote swaps of two copies and spectator identities are implicit. The absolute values sum over $t$ to at most $\sum_t\|(I_D\otimes X_{tu}^\dagger)\eta\|^2=1$. Summing over $u$ proves the claim.

\emph{Interpolating between two circles.}
Set $\lambda=(1+(k-1)z)/k$. Each factor in $p$ acts as $\lambda I+(1-\lambda)U_i$ on the indicated subspace. Expanding and applying the claim gives
\[
 |p(z)|\le M^{-1}(2|\lambda|+|1-\lambda|)^n .
\]
At $z=-a$ we have $\lambda=0$. We move this point to the origin of the $w$-disk. The disk automorphism $z=(w-a)/(1-aw)$ gives $\lambda=(1-a)w/(1-aw)$, so $|\lambda|\le |w|$. On $|w|=r$ the bound is at most $(1+3r)^n/M$, while on $|w|=1$ the unit bound holds. Hadamard's three-circles theorem at $w=a$, where $z=0$, proves \eqref{eq:feedback} after averaging over Alice's transcript and applying the simulation. By symmetry of the input, the same argument applies with the laboratories interchanged.

\emph{From overlap to expected cost.}
Suppose $R=\liminf_n(\log_2 M_n)/n>0$ and write $M=M_n$. The probability of the short transcripts is bounded by $F_{\le c}$ plus the total infidelity, which tends to zero. Hence for either directional bit count $C$,
\[
 \liminf_{n\to\infty}\frac{\E C}{\log_2 M}
 \ge \left(1-\frac{\log_2(1+3r)}{R}\right)
       \frac{\ln(k-1)}{\ln(1/r)} .
\]
Indeed, fix $0<R'<R$. Eventually $\log_2 M\ge nR'$. For any nonnegative $s$ strictly below the displayed bound with $R'$ in place of $R$, set $c=\lfloor s\log_2 M\rfloor$. Then \eqref{eq:feedback} decays exponentially in $n$, so $\Pr(C\le c)\to0$ and $\liminf_n\E C/\log_2 M\ge s$. Let $R'\uparrow R$. Nonpositive bounds hold trivially. For fixed $R$ we can make the displayed lower bound positive by choosing $r$ small enough. For $R=\Theta(\beta^2)$ choose $r=\beta^2/\ln(1/\beta)$ for sufficiently small $\beta$. The first factor tends to one. Since $k=1/\beta+O(1)$ and $\ln(1/r)=2\ln(1/\beta)+\ln\ln(1/\beta)$, the second tends to $1/2$.
\end{proof}

Thus a quadratic yield at $h=2$ would have to pay a nonvanishing communication cost per Bell pair in each direction. Whether LOCC can attain such a yield remains open.\phantomsection\label{end:feedback}
\section{Distillation with imperfect symmetry}\label{app:leak}

\begin{proof}[Proof of Proposition~\ref{prop:robust}]
We use the notation of Section~\ref{sec:leak}. The filter of Appendix~\ref{sec:equal} uses symmetric support to identify a coherence with a diagonal entry. We first keep the coherence explicit and then bound the effect of the antisymmetric component separately for the observable and spectral tests.

For bounded $P,R\ge0$ put $a=B(P,P)$, $c=B(R,R)$ and $z=\Tr[\omega(P\otimes R)F]$. We claim that the phase filter produces an entangled pair of qubits whenever
\begin{equation}\label{eq:unsym}
                         |z|^r>2(ac)^{r/2}.
\end{equation}
Suppose first that $P,R$ have finite rank. Draw $x,y$ independently with covariances $P^{\otimes r},R^{\otimes r}$ as before. The coherence $\bra{y,x}\omega^{\otimes r}\ket{x,y}$ has mean $z^r$ before normalization. The diagonal means are still bounded by $2a^r,2c^r$, since $I+F_r\le2I$ commutes with the tensor square of each covariance in the fourth moment formula. By \eqref{eq:unsym} the $00,11$ minor of the averaged output after partial transposition has negative determinant.

For general bounded $P,R$ compress both by $E_m$ from Appendix~\ref{sec:ppt}. The compressed tensor products converge strongly with uniformly bounded norms. Their traces against $\omega$ therefore converge by finite-rank approximation of $\omega$. The strict inequality \eqref{eq:unsym} persists at the same $r$ for some finite compression. In particular $|z|>\sqrt{ac}$ suffices for distillation at some finite $r$.

For the observable test take $P=X_+$ and $R=X_-$. The operators $S=P\otimes R+R\otimes P$ and $L=P\otimes P+R\otimes R$ lie between zero and identity and commute with $F$. Since $\Tr(\omega S F)=2\Re z$ and $F=I-2\Pi_-$, we obtain
\[
 B(X,X)=a+c-2\Re z-2\Tr(\omega_- S).
\]
As $\Tr(\omega_- S)\le\eta$, the assumed correlation forces $\Re z>(a+c)/2\ge\sqrt{ac}$. This argument requires no swap invariance.

For sharpness take the product state $\ket0\otimes(\cos t\ket0+\sin t\ket1)$ and the observable
$X=\left(\begin{smallmatrix}-\sin t&\cos t\\ \cos t&\sin t\end{smallmatrix}\right)$.
The local means are $-\sin t,\sin t$ and $2\eta=\sin^2t$. Thus this separable state attains the correlation $-2\eta$ even for arbitrarily small positive $\eta$, ruling out any smaller coefficient.

For the spectral claim assume $F\omega F=\omega$. This makes the form $\Tr[\omega(A\otimes B)F]$ symmetric in $A,B$. The first identity in \eqref{eq:vec} therefore allows the same Hermitian decomposition of a minimum eigenvector as in Appendix~\ref{sec:compression}. As each Hermitian part has Rayleigh quotient at least $-\gamma$ when nonzero, equality holds for each such part. Normalizing gives a Hermitian minimum eigenmatrix $X$ of Hilbert--Schmidt norm one. Defining $P,R,S,L$ from this $X$ as above, we now have
\[
 -\gamma= \Tr[\omega(X\otimes X)F]
    =a+c-2\Re z-2\Tr(\omega_- L).
\]
Here the correction involves $L$ because the swap already occurs in the spectral test. In an eigenbasis of $X$ with eigenvalues $x_i$, the antisymmetric basis vectors indexed by $i\ne j$ have $L$-eigenvalues $(x_i)_+(x_j)_+ + (x_i)_-(x_j)_-$. Each is at most $(x_i^2+x_j^2)/2\le1/2$, since $\norm X_{\HS}=1$. Consequently $2\Tr(\omega_-L)\le\eta$ and $|z|-\sqrt{ac}\ge(\gamma-\eta)/2$.

Apply Cauchy--Schwarz to $(P\otimes R)^{1/2}$ and $(P\otimes R)^{1/2}F$ in the form $\Tr(\omega A^\dagger B)$. By swap invariance this gives $|z|^2\le B(P,R)B(R,P)=B(P,R)^2$. The estimate preceding \eqref{eq:finite-ratio}, now with the identity in place of $\Pi$, gives $B(P,R)+\sqrt{ac}\le1/4$. Thus $|z|+\sqrt{ac}\le1/4$. Repeating the argument of \eqref{eq:finite-ratio}--\eqref{eq:strict} with $|z|$ and $\gamma-\eta$ in place of $b$ and $\gamma$ proves \eqref{eq:unsym} at the stated length.\phantomsection\label{end:leak}
\end{proof}
\section{Proofs for bosonic particle partitions}\label{app:exact}

We use the particle partitions and notation of Sections~\ref{sec:unequal} and~\ref{sec:bosoncriteria}.
The occupation isometries have real coefficients in the normalized bases.
Realizing local access to the registers in an experiment is a separate
question \cite{KCP,Morris}.

\subsection{Equal partitions and a global consequence}\label{app:global}

Every particle permutation fixes each vector in the support of a bosonic
state. When $N=2m$, one of these permutations exchanges the entire
registers of the two laboratories. Thus $F\rho=\rho$ on
$\Hh_m\otimes\Hh_m$, as required by Theorem~\ref{thm:equal}. For several
separately symmetric species divided equally, exchange the two halves
of each species. Both arguments also apply to separable infinite-dimensional
one-particle spaces.

\begin{proof}[Proof of Corollary~\ref{cor:global}]
By Theorem~\ref{thm:equal} the state is PPT across $m\cut m$. This is the balanced transpose in \cite[Theorem~3]{hexagon} for one species of size $N$. With $k$ sites retained, the sole term in that theorem's error factor is $k(k-1)/N^4$. Its finitely supported measure works simultaneously for $1\le k\le N$, giving exact equality at $k=1$.
\end{proof}

At $k=N$ the trace-norm error is $O_d(N^{-2})$ for fixed $d$.
The bound alone cannot establish exact separability at finite $N$. The hypothesis
requires zero yield at the stated particle number and does not cover a
sequence of positive yields tending to zero.
\subsection{How a kernel determines a condensate mixture}\label{app:rank}

Failure of one-copy extraction on a single cut constrains the whole
state. In two modes, a polynomial in the kernel determines the possible
condensates through its roots. We then show that the decompositions
on different two-dimensional subspaces fit together.

For symmetric qubits, Augusiak \emph{et al.}~\cite[Theorem~1]{ATSL}
showed that an entangled state with all partial transposes positive
has full rank on the symmetric subspace. Their proof uses the one-versus-rest cut.
Qian, Chen and Chu \cite[Sec.~4.5]{QCC} use kernel polynomials to identify
candidate products and prove uniqueness of the decomposition in the
rank-deficient separable case. For general bipartite systems, Chen and
{\DJ}okovi\'c \cite[Theorem~10]{CDlow} prove distillability for NPT states
of rank equal to the larger local rank. Here the rank bound uses the
particle number, and one-copy failure on any one specified partition
suffices to obtain a condensate mixture in any finite number of modes.

\begin{proof}[Proof of Theorem~\ref{thm:rank}]
Identify $\Hh_j$ with the space $S_j$ of homogeneous complex polynomials
of degree $j$ in $d$ variables. The normalized occupation ket
$\ket{\lambda}$ corresponds to $\sqrt{\binom j\lambda}\,z^\lambda$,
where $\binom j\lambda=j!/\prod_i\lambda_i!$. Orthogonal projection
of a tensor product onto the fully symmetric subspace then acts by
polynomial multiplication. Write $[p,q]=\langle p|\rho|q\rangle$ on
$S_N$.

\emph{Orthogonality from a kernel vector.}
Suppose one-copy extraction fails on a cut of sizes $m,n\ge1$ with
$m+n=N$. Put the $m$-particle side first and transpose it. By
Lemma~\ref{lem:physical}, $Q=\rho^{\Gamma_m}$ has nonnegative form
on all vectors of Schmidt rank at most two. If $a\in S_m$, $b\in S_n$
and $ab\in\ker\rho$, then $\ket{\bar a,b}$ has zero expectation
against $Q$. Every vector in the span of $\ket{\bar a,b}$ and a second
product vector has Schmidt rank at most two. Positivity on that span
forces the cross term to vanish. Undoing the transpose gives
\begin{equation}\label{eq:kernel-cross}
  0=\langle\bar c,g|Q|\bar a,b\rangle=[ag,cb]
  \qquad(c\in S_m,\ g\in S_n).
\end{equation}
Thus $aS_n$ and $bS_m$ are orthogonal for the form $[\cdot,\cdot]$.
Their intersection lies in $\ker\rho$ by positivity of $\rho$.

\emph{Two modes.}
For $d=2$, the rank bound gives a nonzero binary form $f$ in the kernel
since $\dim S_N=N+1$. We first arrange that $f$ has $N$ distinct
projective roots. If a linear factor $\ell$ occurs at least twice, split
the factors of $f=ab$ into groups of degrees $m,n$, placing a copy of
$\ell$ in each group. Then
\[
    (f/\ell)S_1\subseteq aS_n\cap bS_m\subseteq\ker\rho .
\]
We may therefore replace one occurrence of $\ell$ by a new linear
factor while staying in the kernel. Each replacement increases the
number of distinct roots.

Choose representatives $z_1,\ldots,z_N$ of the resulting roots.
The evaluation map from $S_N$ to $\C^N$ is onto, since its kernel is
the line spanned by $f$. Pick $p_i$ with
$p_i(z_j)=\delta_{ij}$. For $i\ne j$, distribute the factors of $f=ab$
so that $a$ vanishes at $z_j$ and $b$ at $z_i$. All roots of $a$
are then among the zeros of $p_i$, and all roots of $b$ among those
of $p_j$. Since the roots are simple, $p_i\in aS_n$ and $p_j\in bS_m$.
Equation~\eqref{eq:kernel-cross} gives $[p_i,p_j]=0$. Expanding
$p$ modulo $f$ in the interpolation basis yields
\[
  [p,p]=\sum_{i=1}^{N}[p_i,p_i]\,|p(z_i)|^2 .
\]
The vector $\bar z_i^{\otimes N}$ represents evaluation at $z_i$.
Thus the nonzero terms give a positive sum of condensate projectors
on distinct orbital lines. Their number equals the rank of the state
by independence of the evaluations.

\emph{Compatibility between planes.}
For general $d$, each laboratory can project all its particles onto
the same two-dimensional subspace $W\subseteq\C^d$. This local filter
implements the unnormalized compression to $\Sym^N W$. Put $T=\sqrt\rho$
and $T_W=T|_{\Sym^N W}$, keeping $\Hh_N$ as the codomain. The compression
is $T_W^\dagger T_W$, so its rank equals $\operatorname{rank}T_W$.
By hypothesis this is at most $N$, in particular whenever
$\operatorname{rank}\rho\le N$. One-copy extraction must still fail
after every nonzero compression, since we could prepend the filter.
The two-mode argument therefore gives a condensate decomposition
on each plane, with weights summing to the success probability.

Choose a plane $W_0$ of maximal compressed rank $r\le N$. We have $r>0$ because pure powers span $\Hh_N$.
Write the compression on $W_0$ as $\sum_{i=1}^r w_i P_N(u_i)$, with
$w_i>0$ and unit orbitals on distinct lines. Choose a basis $x,y_0$
of $W_0$ with $\langle u_i|x\rangle\ne0$ for every $i$. Keeping $x$
fixed, define vector-valued polynomials $F_j$ on $\C^d$ by
\[
 T(x+ty)^{\otimes N}=\sum_{j=0}^N\binom Nj t^j F_j(y).
\]
On $\Sym^N W_0$, the maps $T$ and
$p\mapsto(\sqrt{w_i}\langle u_i^{\otimes N}|p\rangle)_i$ have the same
Gram form. The latter is onto $\C^r$, so composing it with an isometry
gives $T$ on this subspace. Comparing coefficients gives
\begin{equation}\label{eq:planes-vandermonde}
 F_j(y_0)=\sum_{i=1}^r \lambda_i^j v_i,\qquad
 \lambda_i=\frac{\langle u_i|y_0\rangle}{\langle u_i|x\rangle},
 \qquad 0\le j\le N ,
\end{equation}
where the $v_i$ are nonzero and mutually orthogonal. The $\lambda_i$
are distinct, so $F_0,\ldots,F_{r-1}$ are linearly independent at $y_0$.

Take a ball about $y_0$ on which $x,y$ remain independent and a fixed
$r$-row minor of $(F_0,\ldots,F_{r-1})$ stays nonzero. Thus $T$
has rank at least $r$ on $\Sym^N\operatorname{span}\{x,y\}$, and
maximality gives equality. An orbital orthogonal to $x$ would contribute
only to $F_N$. Since $r-1<N$, this would leave the $r$ independent vectors
$F_0,\ldots,F_{r-1}$ in a space of dimension at most $r-1$.
Hence \eqref{eq:planes-vandermonde} holds throughout the ball with
$y$ in place of $y_0$ and with $\lambda_i,v_i$ depending on $y$.

We need a consistent choice of these quantities as the plane varies.
Since $r\le N$, $F_r$ exists and lies in the span of the preceding
columns. Solve $F_r=\sum_{j<r}c_jF_j$ using the fixed minor in ambient
coordinates. The columns are polynomial in $y$, so the $c_j$ are
holomorphic. Substitution of \eqref{eq:planes-vandermonde} and independence
of the $v_i$ show that the $\lambda_i$ are the $r$ simple roots of
$z^r-\sum_{j<r}c_jz^j$. Shrinking the ball, label these roots
holomorphically by the implicit function theorem. Vandermonde inversion
of the first $r$ columns gives holomorphic $v_i$ in the fixed space
$\Hh_N$. At each $y$ these agree up to order with the orthogonal vectors
from the plane decomposition. No regularity of the orbitals was assumed.

By orthogonality the sum $\sum_i\norm{v_i(y)}^2$ equals the constant
$\norm{F_0}^2$. Applying $\partial_{y_k}\partial_{\bar y_k}$ gives
$\sum_i\norm{\partial_{y_k}v_i(y)}^2=0$ for every coordinate $k$.
Thus each $v_i$ is constant. Since $F_1$ is linear, so is
$\lambda_i(y)=\langle v_i|F_1(y)\rangle/\norm{v_i}^2$.
Write this global linear functional as $\langle a_i|y\rangle$.
Since $F_1(x)=F_0=\sum_i v_i$, we have $\langle a_i|x\rangle=1$.
The identity
\[
 T y^{\otimes N}=F_N(y)=
    \sum_i v_i\,\langle a_i|y\rangle^N
\]
extends to every $y$ by polynomial identity. Since pure powers span,
orthogonality now gives
$\rho=T^\dagger T=\sum_i\norm{v_i}^2
\ket{a_i^{\otimes N}}\bra{a_i^{\otimes N}}$.
The normalized orbitals have weights $\norm{v_i}^2\norm{a_i}^{2N}$
summing to $\Tr\rho=1$. The mixture is separable on every cut.\phantomsection\label{end:rank}
\end{proof}

\subsection{Compressing the surplus particles}\label{app:aux}

For the unequal partition $(m+s)\cut m$, the first laboratory splits its
register locally into $A$ and $C$. We transpose the second laboratory $B$.
The auxiliary cut $C\cut AB$ groups the two equal banks together and
changes only the Schmidt rank constraint on the test.

\begin{lemma}\label{lem:aux}
If $\ED(\rho;m)=0$, then for each $r\ge1$ the form of $Q^{\otimes r}$ is nonnegative on every vector of Schmidt rank at most two across $C^r\mid A^rB^r$.
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{lem:aux}]
\emph{Product tests on the auxiliary cut.}
Assume the yield across $AC\cut B$ is zero. On $r$ copies the
laboratory holding $AC$ can project $C^r$ jointly onto any unit vector.
Exchanging $A^r$ and $B^r$ fixes the support of the initial state and
commutes with this projection. The conditional state therefore has
symmetric support. If an outcome of positive probability gave positive
yield, we could repeat on independent blocks and distill the successes.
Theorem~\ref{thm:equal} thus makes every conditional state PPT.
At probability zero the unnormalized positive operator has trace zero
and hence vanishes. Since the projection commutes with transposition on $B^r$, this
proves nonnegativity of $Q^{\otimes r}$ on products across
$C^r\cut A^rB^r$ for every $r$.

\emph{From products to Schmidt rank two.}
Fix $r$ and an isometry $V:\C^2\to C^r$. In the order $A^rB^r,C^r$
put $W=I\otimes V$ and $T=W^\dagger Q^{\otimes r}W$. It suffices to
show $T\ge0$ for every such $V$, since the $C^r$ Schmidt vectors of
any test of rank at most two lie in the range of some $V$.

Keep this $V$ fixed. For every $k$, the product test at length $rk$
applies after compression by $V^{\otimes k}$, even for an arbitrary
joint vector of the $k$ qubits. Hence $T^{\otimes k}$ is block positive
across the qubits and the remaining systems. With the input factor last,
define the map $\Psi$ on qubit matrix units by
\[
  \Psi(\ket i\bra j)=(I\otimes\bra i)T(I\otimes\ket j).
\]
For $u\in(\C^2)^{\otimes k}$ the contraction
$(I\otimes\bra u)T^{\otimes k}(I\otimes\ket u)$ equals
$\Psi^{\otimes k}(\ket{\bar u}\bra{\bar u})$.
Block positivity makes this operator positive for every $u$, so
every tensor power of $\Psi$ is positive.
By M\"uller-Hermes, Reeb and Wolf~\cite[Theorem~2]{MHRW} the map is
completely positive or completely copositive. Equivalently, $T\ge0$
or $T^{\Gamma_2}\ge0$, with $\Gamma_2$ transposing the qubit.

Exchange symmetry makes the two alternatives equivalent. Let $F$
interchange $A$ and $B$ on the three-register space. In the real
occupation bases $FQF=\rho^{\Gamma_A}$, so full transposition gives
$(FQF)^T=Q^{\Gamma_C}$. Let $S$ interchange $A^r$ and $B^r$ and act
trivially on the qubit. After regrouping, $F^{\otimes r}W=WS$.
Transposing the qubit reverses the order of the two isometry factors
on that register, so even for complex $V$ we have
\[
 T^{\Gamma_2}
   =W^T (Q^{\Gamma_C})^{\otimes r}\bar W
   =\big[W^\dagger(FQF)^{\otimes r}W\big]^T
   =(STS)^T .
\]
Full transposition and unitary conjugation preserve positivity.
In either case $T\ge0$, as required.
\end{proof}

A negative auxiliary test of Schmidt rank at most two on $r$ copies
therefore proves distillability across $AC\cut B$. The first successful
physical filter may require more than $r$ copies, as
Proposition~\ref{prop:separation} shows. We first use the lemma at
$r=1$ to settle three classes of unequal partitions.

\subsection{Proof for the three classes of unequal cuts}\label{app:classes}

\begin{proof}[Proof of Theorem~\ref{thm:classes}]
PPT rules out distillation on any cut. For the other implication,
assume $\ED=0$ and use Lemma~\ref{lem:aux} at $r=1$. Let $\Pi$ project
$AC$ onto $\Hh_{m+s}$ and act trivially on $B$. Call $w$ a lift of a
physical vector $v$ if $\Pi w=v$. Since $Q=\Pi Q\Pi$, we have
$\langle v|Q|v\rangle=\langle w|Q|w\rangle$. It suffices to find
lifts of Schmidt rank at most two across $C\cut AB$ for a dense set of
physical vectors in each invariant block of $Q$.

For (i) and (iii) choose the one-particle basis before taking the
partial transpose. A common change of modes acts by the induced
unitaries on $A,C$ and the conjugate unitary on $B$ after transposition.
This preserves both positivity and auxiliary Schmidt ranks.
We lift one row at a time.
The coefficient for projecting occupations $\lambda-\gamma,\gamma$
on $A,C$ to occupation $\lambda$ on $AC$ is
\begin{equation}\label{eq:lift-occupation}
  \left(\frac{\binom m{\lambda-\gamma}\binom s\gamma}
                   {\binom{m+s}\lambda}\right)^{1/2}
   \qquad (\gamma\le\lambda,\ |\gamma|=s).
\end{equation}
This follows by counting strings or multiplying normalized monomials.
We divide by this positive coefficient whenever we lift a basis vector.

\emph{Case (i). Diagonal occupations.}
For Dicke mixtures, Gulati, Nechita and Pellegrini
\cite[Theorem~4.20 and Corollary~4.21]{GNP} characterize PPT on a fixed
partition and show that PPT on the most balanced partition implies PPT
on all partitions. For marginals of a single Dicke state with at least
two occupied modes, Szalay and Ny\'ari \cite{SN} establish NPT across
every nontrivial partition. Here we convert a negative test for a general
Dicke mixture into distillability on the very partition being tested.

Label occupations of $AC,B$ by $\lambda,\kappa$. A nonzero matrix element
of $Q$ requires $\lambda+\kappa'=\lambda'+\kappa$. Within a block of
fixed difference $\Delta=\lambda-\kappa$, the positive part $\Delta_+$
contains at least $s$ particles since $\sum_i\Delta_i=s$. Choose a
single $\gamma\le\Delta_+$ with $|\gamma|=s$. Every $\lambda$ in the
block contains $\gamma$, so \eqref{eq:lift-occupation} lifts the entire
block with the same $C$ vector $\ket\gamma$. Every lifted test has
auxiliary rank at most one.

\emph{Case (iii). A conserved one-body charge.}
Here $s=1$. In an eigenbasis of $h$ write $e$ for the list of eigenvalues. The
charge difference $e\cdot(\lambda-\kappa)$ is fixed in each block of $Q$
because a nonzero entry requires
$e\cdot(\lambda+\kappa')=e\cdot(\lambda'+\kappa)$.
If the $m+1$ particles of $AC$ all occupy the lowest eigenspace, this
difference is at most $e_{\min}$. If they all occupy the highest, it is
at least $e_{\max}$. The two possibilities cannot occur in the same block.
Thus for each block there is an extreme eigenspace $U$ such that every
$\lambda$ has a particle outside $U$. Split off one such particle in
each row. All the $C$ vectors then lie in $U^\perp$, of dimension at
most two in three modes or in four modes with two doublets.

\emph{Case (ii). Two modes.}
If $m=1$, the physical laboratory $B$ is a qubit. Every physical test
already has Schmidt rank at most two across $AC\cut B$, so
Lemma~\ref{lem:physical} gives the claim directly. Such a vector also has
a lift of auxiliary rank at most two. Factor each nonzero component of
the pair of binary forms into a linear factor and a degree-$s$ cofactor.
For $m\ge2$ write a physical vector as $m+1$ binary forms of degree
$m+s$, indexed by the occupations of $B$. A lift of auxiliary rank
at most two uses the same two degree-$s$ forms on $C$ in every component.
Since projection acts by polynomial multiplication, the physical vectors
with such lifts are precisely the image of
\[
  (h_1,h_2,(a_i,b_i)_{i=1}^{m+1})
    \longmapsto (h_1 a_i+h_2 b_i)_{i=1}^{m+1},
    \qquad h_1,h_2\in S_s,\quad a_i,b_i\in S_m .
\]
We show that this image is dense by finding a point where the differential
is onto. Set $h_1=x^s,h_2=y^s$. Varying $a_i,b_i$ fills the coefficients
of $y$-degrees $0,\ldots,m$ and $s,\ldots,s+m$ in component $i$.
If $k=s-m-1\le0$, the image is already the whole space. Otherwise
we must fill the $k$ missing degrees $m+1,\ldots,s-1$ simultaneously
in all components by varying $h_1,h_2$. The hypothesis gives
$(m-1)k\le2m$.

For $m\ge3$ we have $k\le2$ or $(m,k)=(3,3)$. Choose $m+1$ distinct
pairs $(a_i,b_i)$ from
\[
  (x^{m-j}y^j,0),\quad (0,x^{m-j}y^j),
  \qquad j=0,k,2k,\ldots,\lfloor m/k\rfloor k .
\]
There are $2(1+\lfloor m/k\rfloor)\ge m+1$ choices. In component $i$
the missing coefficients come from indices $m+1-j,\ldots,s-1-j$
of the variation of the selected $h_1$ or $h_2$. For each form these
intervals are disjoint and lie in $\{1,\ldots,s-1\}$. This includes
$(m,k)=(3,3)$, where the intervals are $4,\ldots,6$ and $1,\ldots,3$.
We can prescribe the missing coefficients independently and then
correct all other degrees by varying $a_i,b_i$.

For $m=2$ choose the three pairs $(x^2,0),(y^2,x^2),(0,y^2)$.
Suppose a linear combination of the missing coefficient rows of the
differential vanishes. For component $i$ record the multipliers in a
polynomial $L_i(z)$ of degree less than $k$, in order of increasing
missing degree, starting at $z^0$. For degree $3+t$, $0\le t<k$,
the factors $x^2,y^2$ select indices $3+t,1+t$ of the corresponding
variation. Recording index $j$ at $z^{j-1}$, the coefficients of the
variations of $h_1,h_2$ give, respectively,
\[
  z^2L_1+L_2=0,\qquad z^2L_2+L_3=0 .
\]
Hence $L_3=z^4L_1$, which forces all three to vanish since $k\le4$.
Again the differential is onto.

Surjectivity of the differential gives a Euclidean open set in the
image, hence Zariski density. By Chevalley's theorem \cite{Stacks}
the image of this polynomial map between complex affine spaces is
constructible. Since the target is irreducible, one of the finitely
many locally closed pieces of the image is Zariski dense. Being open
in its closure, this piece is Zariski open in the target. It is also
Euclidean dense since a proper algebraic set has
empty interior. Continuity of the quadratic form gives $Q\ge0$ on the
whole physical split space.\phantomsection\label{end:classes}
\end{proof}

\subsection{A criterion using occupation differences}\label{app:cover}

The connected components of the graph in Section~\ref{sec:bosoncriteria}
give invariant blocks of $Q$ even when $\rho$ has coherences between
occupations.

\begin{proof}[Proof of Proposition~\ref{prop:cover}]
Choose a negative test in a single component. In each row we have
$\lambda\ge w_+\ge\nu$ for a chosen $\nu$. Replace $\ket{\lambda}_{AC}$
by $\ket{\lambda-\nu}_A\ket\nu_C$ divided by the positive projection
coefficient in \eqref{eq:lift-occupation}. Projection onto the physical
space recovers the original test, so the quadratic form of $Q$ is
unchanged. At most two vectors of $C$ are needed. Lemma~\ref{lem:aux}
now gives distillability.

For the last assertion a nonzero entry between $(\lambda,\kappa)$ and
$(\lambda',\kappa')$ requires an entry of $\rho$ between
$\lambda+\kappa'$ and $\lambda'+\kappa$. Their difference is $w-w'$.
Along a path these differences add. Thus within a component the possible
$w$ lie at a point or on an affine line of coordinate sum one. At a point
some coordinate is positive. On a line the sets where the individual
coordinates are positive are open rays, the whole line or empty. They
cover the line. If none is the whole line, the largest ray of each
orientation still gives a cover. At an integral row a positive coordinate
is at least one, so the corresponding unit occupations suffice.
\end{proof}

For $s=1$ this includes an arbitrary occupation diagonal with a single
conjugate pair of off-diagonal entries. In two modes the criterion also
applies for any $s$ if all occupation changes in the first mode are
multiples of an integer $L$ with $2L>N$. Indeed $w_1$ lies in
$[-m,m+s]$ and is fixed modulo $L$ within a component. It takes at
most two values, each determining $w_2=s-w_1$. Each $w_+$ contains
at least $s$ particles, so one choice of $\nu$ for each difference
suffices.

\subsection{One auxiliary test can require many physical copies}\label{app:separation}

\begin{proof}[Proof of Proposition~\ref{prop:separation}]
Before normalization write the partial transpose as $H-\eps J$,
with $J=\ket{0,0}\bra{0,0}$ in local excitation counts. At $\eps=0$
the operator before transposition is the sum, for $R=1,2$, of the
uniform phase averages of the unnormalized projectors on
$(\ket0+\sqrt R e^{\ii\theta}\ket1)^{\otimes5}$. Hence $H$ is separable.

To find the kernel, remove the local diagonal factors
$\sqrt{\binom3i}$ and $\sqrt{\binom2j}$ by inverse congruence.
This preserves Schmidt ranks of tests and leaves $J$ unchanged.
The transformed $H$ splits by $i-j$, with entries $1+2^{i+j'}$
between $(i,j)$ and $(i',j')$ in the same block. Each block is the sum
of two rank-one forms with vectors proportional to $(1)_j$ and $(2^j)_j$.
Only the blocks of differences zero and one have three rows and hence a
kernel. In order of increasing $j$ each kernel is spanned by $(2,-3,1)$.
The full kernel therefore consists of coefficient matrices
\[
 \begin{pmatrix}
  2a&0&0\\ 2b&-3a&0\\0&-3b&a\\0&0&b
 \end{pmatrix}.
\]
Every nonzero such matrix has rank three, as seen from its first or
last three rows. Thus $H$ has a strictly positive minimum on the compact
set of physical unit vectors of Schmidt rank at most two. In particular
$\langle H\rangle\ge\mu\langle J\rangle$ on these tests for some fixed
$\mu>0$. Since $H$ and $J$ are separable, the alternating comparison
in Appendix~\ref{app:qutrit} excludes extraction whenever $r\eps\le\mu$.

Undo the congruence and take a unit kernel vector $v$ from the
difference-zero block. It gives expectation
$-\eps|\langle 0,0|v\rangle|^2<0$, while $H-\eps J\ge-\eps I$.
The normalization stays bounded above and away from zero, giving
$\gamma=\Theta(\eps)$. In every row of this vector the larger bank has
at least one particle in mode zero. The lift in \eqref{eq:lift-occupation}
therefore uses the same mode-zero vector on $C$ in every row, giving
the rank-one auxiliary test.

For the matching physical upper bound, project one particle of the
larger bank onto mode zero. The projection multiplies the weight of
the $k$-excitation sector by $(5-k)/5$. Success leaves four particles
divided equally, with weights proportional to
$\binom4k(1+2^k-\eps\mathbf1_{\{k=0\}})$. Removing the corresponding
local diagonal factors gives the same test in the difference-zero block.
The partial transpose of the normalized conditional state thus has
minimum eigenvalue at most $-c\eps$ for some $c>0$. By
Theorem~\ref{thm:equal}, $O(1/\eps)$ successful projections suffice.
Requiring every projection in this block to succeed still gives positive
probability.\phantomsection\label{end:copies}
\end{proof}

\subsection{Limits of the two-mode density argument}

The inequality in Theorem~\ref{thm:classes}(ii) is sharp for the
density argument in Appendix~\ref{app:classes}. The two
generators lie in a two-plane of \(S_s\), even if they are dependent.
The Grassmannian of such planes has complex dimension \(2(s-1)\).
For each fixed plane the \(m+1\) output forms use at most
\(2(m+1)^2\) coefficients in total. Subtracting this upper bound on
the dimension of the image, including the choice of plane, from the
target dimension gives
\[
  (m+1)(m+s+1)-2(s-1)-2(m+1)^2=(m-1)s-m(m+2)+1 .
\]
When the difference is positive the Zariski closure is proper.
The one-copy auxiliary lifts then fail to be dense. This dimension
count leaves distillability outside (ii) undecided.
\clearpage
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\urlstyle{same}
\renewcommand{\bibfont}{\small}
\setlength{\bibsep}{3pt plus .4pt}

\end{document}